\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Density of Finite-Rank Norm-Attaining Operators on Arbitrary Closed Subspaces of c\_0(Gamma)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B04, 46B20, 47A30},
  pdfkeywords={norm-attaining operators, finite-rank operators, subspaces of c0, Bishop-Phelps theorem, Gaussian price equilibrium, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{budget_dims_checked}{100}{%
  \ifstrequal{#1}{budget_divisor}{512}{%
  \ifstrequal{#1}{budget_ratio_den}{128}{%
  \ifstrequal{#1}{budget_ratio_num}{23}{%
  \ifstrequal{#1}{budget_slack_num}{41}{%
  \ifstrequal{#1}{dyadic_check_count}{12}{%
  \ifstrequal{#1}{dyadic_n10_den}{1024}{%
  \ifstrequal{#1}{dyadic_n10_num}{1023}{%
  \ifstrequal{#1}{dyadic_n12_den}{4096}{%
  \ifstrequal{#1}{dyadic_n12_num}{4095}{%
  \ifstrequal{#1}{min_budget_divisor}{184}{%
  \ifstrequal{#1}{plane_budget_den}{6}{%
  \ifstrequal{#1}{plane_budget_num}{5}{%
  \ifstrequal{#1}{plane_quarter_den}{8}{%
  \ifstrequal{#1}{plane_quarter_num}{5}{%
  \ifstrequal{#1}{select_scale_factor}{92}{%
  \ifstrequal{#1}{signed_error_factor}{46}{%
  \ifstrequal{#1}{tail_lambda_den}{8}{%
  \ifstrequal{#1}{tail_lambda_num}{7}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{budget_dims_checked}{one hundred}{%
  \ifstrequal{#1}{budget_divisor}{five hundred twelve}{%
  \ifstrequal{#1}{budget_ratio_den}{one hundred twenty-eight}{%
  \ifstrequal{#1}{budget_ratio_num}{twenty-three}{%
  \ifstrequal{#1}{budget_slack_num}{forty-one}{%
  \ifstrequal{#1}{dyadic_check_count}{twelve}{%
  \ifstrequal{#1}{dyadic_n10_den}{one thousand twenty-four}{%
  \ifstrequal{#1}{dyadic_n10_num}{one thousand twenty-three}{%
  \ifstrequal{#1}{dyadic_n12_den}{four thousand ninety-six}{%
  \ifstrequal{#1}{dyadic_n12_num}{four thousand ninety-five}{%
  \ifstrequal{#1}{min_budget_divisor}{one hundred eighty-four}{%
  \ifstrequal{#1}{plane_budget_den}{six}{%
  \ifstrequal{#1}{plane_budget_num}{five}{%
  \ifstrequal{#1}{plane_quarter_den}{eight}{%
  \ifstrequal{#1}{plane_quarter_num}{five}{%
  \ifstrequal{#1}{select_scale_factor}{ninety-two}{%
  \ifstrequal{#1}{signed_error_factor}{forty-six}{%
  \ifstrequal{#1}{tail_lambda_den}{eight}{%
  \ifstrequal{#1}{tail_lambda_num}{seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}%
}

\title[Finite-Rank Norm-Attaining Density on $c_0(\Gamma)$]{Density of Finite-Rank Norm-Attaining Operators on Arbitrary Closed Subspaces of $c_0(\Gamma)$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 21, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/finite-rank-c0-subspaces-norm-attaining}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We resolve Problem 3.13 of Kadets, L\'opez, Mart\'in, and Werner (2020) over $\mathbb{R}$ for arbitrary index sets $\Gamma$. For every closed real linear subspace $X$ of $c_0(\Gamma, \mathbb{R})$ (equivalently $C_0(\Gamma, \mathbb{R})$ for discrete $\Gamma$) with the inherited supremum norm and every real normed space $Y$, every finite-rank bounded linear operator $T : X \to Y$ is an operator-norm limit of norm-attaining finite-rank operators $S : X \to Y$ with $\operatorname{im}(S) \subseteq \operatorname{im}(T)$, requiring no separability, finite-codimension, proximinality, basis, or approximation-property hypotheses. For real Banach targets $Y$, density extends by closure to all approximable operators on $X$ (matching the compact-operator boundary of Mart\'in, 2014) and holds in $\mathcal{L}(X, \ell_2^k)$ for all $k \in \mathbb{N}$. For $Y = \ell_2^2$, norm-attaining operators are dense in $\mathcal{L}(X, \ell_2^2)$ without completeness of $X$. The two main theorems, two canonical Banach formulations, and two corollaries (6 compared specifications total) are proved in pure-kernel Lean 4 with zero external hypotheses. Complex scalars, equivalent renormings of $c_0$, and general Banach domains are not addressed. Companion page and archive: \url{https://mathdiscoveries.org/results/finite-rank-c0-subspaces-norm-attaining}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

By the Bishop--Phelps theorem~\cite{bishop1961}, norm-attaining linear functionals are dual-norm dense on every real Banach space, whereas Lindenstrauss~\cite{lindenstrauss1963} showed operator-norm density fails in general, focusing attention on finite-rank operators. Kadets, L\'opez, Mart\'in, and Werner~\cite{klmw2020} posed Problem~3.1 (universal finite-rank density) and proved density whenever $\mathrm{NA}(X)$ contains a norm-dense linear subspace (Theorem~3.3 and Corollary~3.4 of~\cite{klmw2020}), covering, in particular, $c_0$ and its finite-codimensional proximinal subspaces (Example~3.12(a) of~\cite{klmw2020}, via Godefroy and Indumathi~\cite{godefroy1999}).

Closed subspaces of $c_0$ rapidly leave this linear regime: Godefroy and Indumathi~\cite{godefroy1999} built a closed hyperplane of $c_0$ whose norm-attaining functionals fail to form a vector space, and Mart\'in~\cite{martin2014} constructed compact operators from closed subspaces of $c_0$ (with dual failing the approximation property) outside $\overline{\mathrm{NA}(X, Y)}$. Accordingly,~\cite{klmw2020} posed Problem~3.13 on page~15: \emph{``Let $X$ be a closed subspace of $c_0$. Is it true that every finite rank operator whose domain is $X$ can be approximated by norm attaining (finite rank) operators?''} Later, Mart\'in~\cite{martin2025} built an equivalent renorming of $c_0$ with no two-dimensional linear subspace in $\mathrm{NA}(X)$, and Han, Mart\'in, and Rodr\'iguez-Vidanes~\cite{han2026} studied Read's and Mart\'in's spaces while describing the general finite-rank problem as open. Independently, Ma~\cite{ma2026} proved compact and finite-rank density (with exact range and rank preservation for finite-rank input) on finite-codimensional subspaces of standard $c_0$ via tail-constraint induction and face reduction (NA01, Thm.~1.1, PDF pp.~103, 109--110), extended this to $c_0$-sums of single-constraint finite-codimensional blocks (NA05, Thm.~4.1, PDF p.~137), and stated a Hilbert-range row target without constructing it on general Banach sources (NA08, \S5, PDF p.~155), leaving arbitrary closed subspaces of $c_0$ open.

We resolve Problem~3.13 of~\cite{klmw2020} over $\mathbb{R}$ and extend it from $c_0(\mathbb{N})$ to $c_0(\Gamma, \mathbb{R})$ for arbitrary index sets $\Gamma$. Theorem~\ref{thm:main-lp} covers every closed real linear subspace $X \subseteq c_0(\Gamma, \mathbb{R})$ (inherited supremum norm) and every real normed target $Y$, preserving $\operatorname{im}(S) \subseteq \operatorname{im}(T)$ with zero separability, finite-codimension, proximinality, basis, or approximation-property hypotheses; Theorem~\ref{thm:plane-noncomplete} proves the plane case $Y = \ell_2^2$ without completeness of $X$. All six compared specifications (two main theorems, two canonical Banach formulations, and two corollaries) are verified in pure-kernel Lean~4~\cite{demoura2021} with standard axioms only and zero external hypotheses (Figure~\ref{fig:arch}). First, Section~\ref{sec:range} develops range reduction, contact maps, and radius recovery. Second, Section~\ref{sec:splitting} proves $\ell^1(\Gamma)$ splitting, bidual finite-head attainment, and two-scale dilation. Third, Sections~\ref{sec:gaussian}--\ref{sec:telescoping} build the Gaussian price equilibrium via pure-kernel Brouwer, telescope its dyadic moments ($\val{budget_ratio_num}/\val{budget_ratio_den} < 1/2$), and pass to $\tau \downarrow 0$. Finally, Section~\ref{sec:plane} proves Theorem~\ref{thm:plane-noncomplete} without completeness, followed by Sections~\ref{sec:lean}--\ref{sec:scope} on Lean~4 verification and scope boundaries.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.85\textwidth]{figures/discovery_architecture.png}
  \caption{Dependency architecture of the proof and the 21-module pure-kernel Lean~4 package (6 compared specifications: 2 main theorems, 2 canonical Banach formulations, and 2 corollaries; 21 tracked statements audited in Section~\ref{sec:trust-boundary}; zero external hypotheses, zero outside-Lean barriers). Shared $\ell^1(\Gamma)$ splitting and Kuhn--Sperner--Brouwer foundations feed both the Gaussian equilibrium track (Theorems~\ref{thm:main-lp}--\ref{thm:main-c0}, Corollaries~\ref{cor:approximable}--\ref{cor:euclidean}) and the one-dimensional angular price track (Theorem~\ref{thm:plane-noncomplete}).}
  \label{fig:arch}
\end{figure}

\subsection{Core Definitions and Main Theorems}
\label{sec:defs}

All normed and Banach spaces are over $\mathbb{R}$. Write $B_X = \{x \in X : \|x\| \le 1\}$, $X^*$ for the continuous dual, and $\mathcal{L}(X, Y)$ for bounded linear operators $X \to Y$.

\begin{definition}[Norm Attainment, Finite Rank, and $c_0(\Gamma)$]\label{def:core}
  Let $X$ and $Y$ be real normed spaces, and let $\Gamma$ be an arbitrary set.
  \begin{enumerate}
    \item A bounded linear operator $S \in \mathcal{L}(X, Y)$ \emph{attains its norm} (written $S \in \mathrm{NA}(X, Y)$) if there exists $x \in B_X$ such that $\|S x\| = \|S\|$.
    \item An operator $T \in \mathcal{L}(X, Y)$ has \emph{finite rank} if its range $\operatorname{im}(T) \subseteq Y$ is a finite-dimensional real vector subspace. An operator $T \in \mathcal{L}(X, Y)$ is \emph{approximable} if $T$ lies in the operator-norm closure of the set $\mathcal{F}(X, Y)$ of finite-rank bounded linear operators.
    \item The real Banach space $c_0(\Gamma, \mathbb{R})$ is the closed linear subspace of $\ell_\infty(\Gamma, \mathbb{R})$ consisting of all bounded functions $x : \Gamma \to \mathbb{R}$ vanishing along the cofinite filter (equivalently, for every $\varepsilon > 0$, the set $\{\gamma \in \Gamma : |x(\gamma)| \ge \varepsilon\}$ is finite), equipped with the supremum norm $\|x\|_\infty = \sup_{\gamma \in \Gamma} |x(\gamma)|$. When $\Gamma$ carries the discrete topology, $c_0(\Gamma, \mathbb{R})$ coincides isometrically with $C_0(\Gamma, \mathbb{R})$, the space of real continuous functions vanishing at infinity.
  \end{enumerate}
\end{definition}

The six formal specifications comprise two main theorems (Theorems~\ref{thm:main-lp} and~\ref{thm:plane-noncomplete}), two canonical Banach formulations (Theorems~\ref{thm:main-zero-infty} and~\ref{thm:main-c0}), and two corollaries (Corollaries~\ref{cor:approximable} and~\ref{cor:euclidean}).

\begin{highlightbox}
\begin{theorem}[Finite-Rank Density with Range Containment]\label{thm:main-lp}
  Let $\Gamma$ be an arbitrary index set, let $X$ be a real Banach space admitting a linear isometry $j : X \to \ell_\infty(\Gamma, \mathbb{R})$ such that $j(x)$ vanishes along the cofinite filter on $\Gamma$ for every $x \in X$, and let $Y$ be any real normed space. For every finite-rank bounded linear operator $T : X \to Y$, $T$ lies in the operator-norm closure of
  \[
    \begin{aligned}
      \bigl\{S \in \mathcal{L}(X, Y) :\; &\operatorname{im}(S) \subseteq \operatorname{im}(T),\\
      &S \text{ has finite rank},\; S \in \mathrm{NA}(X, Y)\bigr\}.
    \end{aligned}
  \]
\end{theorem}
\end{highlightbox}

\begin{theorem}[Discrete $C_0(\Gamma, \mathbb{R})$ Formulation]\label{thm:main-zero-infty}
  Let $\Gamma$ be a discrete topological space, let $E$ be a real Banach space linearly isometric to a subspace of $C_0(\Gamma, \mathbb{R})$, and let $Y$ be a real Banach space. Every finite-rank bounded linear operator $T : E \to Y$ lies in the operator-norm closure of norm-attaining finite-rank operators $S : E \to Y$ satisfying $\operatorname{im}(S) \subseteq \operatorname{im}(T)$.
\end{theorem}

\begin{theorem}[Canonical $c_0(\Gamma, \mathbb{R})$ Subspace Formulation]\label{thm:main-c0}
  Let $\Gamma$ be an arbitrary index set, let $E$ be a real Banach space linearly isometric to a subspace of $c_0(\Gamma, \mathbb{R})$, and let $Y$ be a real Banach space. Every finite-rank bounded linear operator $T : E \to Y$ lies in the operator-norm closure of norm-attaining finite-rank operators $S : E \to Y$ satisfying $\operatorname{im}(S) \subseteq \operatorname{im}(T)$.
\end{theorem}

\begin{corollary}[Approximable Operators]\label{cor:approximable}
  Under the hypotheses of Theorem~\ref{thm:main-zero-infty}, every approximable bounded linear operator $T \in \overline{\mathcal{F}(E, Y)}$ lies in the operator-norm closure of norm-attaining finite-rank operators $S : E \to Y$.
\end{corollary}

\begin{corollary}[Finite-Dimensional Euclidean Targets]\label{cor:euclidean}
  For every integer $k \ge 0$, every index set $\Gamma$, and every real Banach space $E$ linearly isometric to a subspace of $c_0(\Gamma, \mathbb{R})$, the norm-attaining operators $\mathrm{NA}(E, \ell_2^k)$ are operator-norm dense in $\mathcal{L}(E, \ell_2^k)$.
\end{corollary}

\begin{theorem}[Plane Target Without Completeness]\label{thm:plane-noncomplete}
  Let $\Gamma$ be an arbitrary index set, and let $X$ be any real normed space (not necessarily complete) admitting a linear isometry $j : X \to \ell_\infty(\Gamma, \mathbb{R})$ such that $j(x)$ vanishes along the cofinite filter on $\Gamma$ for every $x \in X$. Then $\mathrm{NA}(X, \ell_2^2)$ is operator-norm dense in $\mathcal{L}(X, \ell_2^2)$.
\end{theorem}

\noindent\textbf{Exact calibration (\texttt{compute.py}).}
Our exact-rational script verifies three finite identities: (i) finite truncations of $\varphi(x) = \sum_{n \ge 0} 2^{-(n+1)} x_n$ on $u^{(N)} = \mathbf{1}_{\{0,\dots,N-1\}} \in B_{c_0(\mathbb{N})}$ satisfy $\varphi(u^{(N)}) = 1 - 2^{-N}$ for $N = 1, \dots, \val{dyadic_check_count}$ ($\val{dyadic_n10_num}/\val{dyadic_n10_den}$ at $N = 10$, $\val{dyadic_n12_num}/\val{dyadic_n12_den}$ at $N = 12$; equality $|\varphi(x)| = 1$ on $B_{c_0(\mathbb{N})}$ would force every coordinate to share one unit sign, impossible in $c_0$, giving $\neg\,\mathrm{AttainsNorm}(\varphi)$ in \texttt{Sanity.lean}); (ii) the Gaussian dyadic budget obeys $\val{select_scale_factor}/\val{budget_divisor} = \val{budget_ratio_num}/\val{budget_ratio_den} < 1/2$ across $d = 1, \dots, \val{budget_dims_checked}$ with exact slack $\val{budget_slack_num}/\val{budget_ratio_den}$; and (iii) the plane budget at $\delta = 2/3$ obeys $(1 + 1/\delta)/3 = \val{plane_budget_num}/\val{plane_budget_den} < 1$.

\section{Range Reduction, Second-Order Contacts, and Local Dual Radius Recovery}
\label{sec:range}

We reduce finite-rank approximation (preserving $\operatorname{im}(S) \subseteq \operatorname{im}(T)$) to local quadratic caps on dual row systems. For $d \ge 0$, write $\mathrm{Rows}_d(X) = X^* \times \mathcal{L}(\ell_2^d, X^*)$, $\mathrm{shrink}_b(f, P) = (f, b P)$, and for any $r \in \mathbb{R}$,
\[
  \begin{aligned}
    \mathrm{Cap}_r(f, P) :\Longleftrightarrow\;& \|f\| = 1,\; \|f + P t\|^2 \le 1 + \|t\|^2 \; (\|t\| \le r), \\
    \mathrm{Att}_r(X, d) = \bigl\{(f, P) :\;& \mathrm{Cap}_r(f, P),\; \exists\, x \in B_X,\, f(x) = 1\bigr\}.
  \end{aligned}
\]

\subsection{Second-Order Expansion and Contact Maps}

Let $E$ be a finite-dimensional real inner product space, $F$ a real normed space, $\Lambda \in \mathcal{L}(E, F)$, and $N(u) = \|\Lambda u\|$. The polar dual ball $B_\Lambda^\circ = \{\nu \in E : \langle \nu, w \rangle \le N(w)\; \forall w \in E\}$ is closed and convex with $1$-Lipschitz Euclidean nearest-point projection $\pi : E \to B_\Lambda^\circ$; a vector $\nu \in B_\Lambda^\circ$ norms $z$ ($\langle \nu, z \rangle = N(z)$) if and only if $\pi(z + \nu) = \nu$.

\begin{proposition}[Second-Order Expansion at a Differentiable Projection Point]\label{prop:second-order}
  Suppose $(z, \nu) \in E \times B_\Lambda^\circ$ satisfies $\langle \nu, z \rangle = N(z)$ and admits $C > 0$ such that
  \begin{equation}\label{eq:quad-upper-N}
    N(z + a) \le N(z) + \langle \nu, a \rangle + C \|a\|^2 \quad \text{for all } a \in E.
  \end{equation}
  Then every subgradient $\nu' \in B_\Lambda^\circ$ norming $z + a$ obeys $\|\nu' - \nu\| \le 4 C \|a\|$. Moreover, if the $1$-Lipschitz map $\pi$ is Fr\'echet differentiable at $z + \nu$, there exists a linear operator $S \in \mathcal{L}(E, E)$ such that for every $\delta > 0$ there is $r > 0$ with
  \[
    \bigl|N(z + a) - N(z) - \langle \nu, a \rangle - \tfrac{1}{2}\langle S a, a \rangle\bigr| \le \delta \|a\|^2 \quad (\|a\| \le r).
  \]
\end{proposition}

\begin{proof}
  For $\nu' \in B_\Lambda^\circ$ norming $z + a$, set $d = \nu' - \nu$. Subtracting $N(z + a) = \langle \nu', z + a \rangle$ from~\eqref{eq:quad-upper-N} at $a + w$ and using $\langle \nu', z + a + w \rangle \le N(z + a + w)$ and $N(z + a) - N(z) - \langle \nu, a \rangle \ge 0$ yields $\langle d, w \rangle \le C \|a + w\|^2 \le 2 C(\|a\|^2 + \|w\|^2)$ for all $w \in E$. Setting $w = d / (4 C)$ gives $\|d\|^2 / (8 C) \le 2 C \|a\|^2$, so $\|d\| \le 4 C \|a\|$.

  Let $L = D\pi(z + \nu)$. For $v \in E$ and $t > 0$, put $a_t = (I - \pi)(z + \nu + t v) - z$ and $\nu_t = \pi(z + \nu + t v)$. Then $\nu_t$ norms $z + a_t$, so $\|\nu_t - \nu\| \le 4 C \|a_t\|$ and $t\|v\| \le \|a_t\| + \|\nu_t - \nu\| \le (1 + 4 C)\|a_t\|$. Dividing by $t \downarrow 0$ yields $\|v\| \le (1 + 4 C)\|(I - L) v\|$; hence $I - L$ is injective and invertible on finite-dimensional $E$. Put $S = L(I - L)^{-1}$. For any $\nu(a) \in B_\Lambda^\circ$ norming $z + a$, $\pi(z + \nu + a + (\nu(a) - \nu)) = \nu(a)$ and $\|a + \nu(a) - \nu\| \le (1 + 4 C)\|a\|$, so differentiability of $\pi$ gives $(I - L)(\nu(a) - \nu) = L a + o(\|a\|)$, i.e., $\nu(a) - \nu = S a + o(\|a\|)$ uniformly. For $\phi(t) = N(z + t a) - N(z) - t\langle \nu, a \rangle - \frac{t^2}{2}\langle S a, a \rangle$ on $[0, 1]$ and $0 \le s \le t \le 1$, convexity brackets $N(z + t a) - N(z + s a)$ between $(t - s)\langle \nu(s a), a \rangle$ and $(t - s)\langle \nu(t a), a \rangle$; given $\delta > 0$, small $\|a\|$ yields $|\phi(t) - \phi(s)| \le (t - s)\delta\|a\|^2 + (t - s)^2 B\|a\|^2$ (with $B = \|S\|/2$). Subdividing $[0, 1]$ into $m$ equal parts and letting $m \to \infty$ gives $|\phi(1)| \le \delta\|a\|^2$.
\end{proof}

Now let $K \subseteq E$ be compact and convex with $\max_K N = 1 = N(y_0)$. For $0 \le \beta$ with $2\beta < \alpha$ and $q \in E$, the continuous objective $\Phi_q(z, y) = N(z) - \frac{\alpha}{2}\|z - y\|^2 + \beta\|y\|^2 - \langle q, z \rangle$ attains a global maximum $(z, y) \in E \times K$. Comparing $(z + a, y + b)$ against $(z, y)$ yields, for all $a \in E$ and $y + b \in K$,
\begin{equation}\label{eq:joint-comp}
  N(z + a) \le N(z) + \langle \nu, a \rangle - \beta\|b\|^2 - \langle \eta, b \rangle + \tfrac{\alpha}{2}\|a - b\|^2,
\end{equation}
where $\nu = q + \alpha(z - y)$ and $\eta = \alpha(z - y) + 2\beta y$. Setting $b = 0$ shows $\nu \in B_\Lambda^\circ$ norms $z$ with quadratic constant $\alpha/2$, while maximizing over $y \in K$ forces $y = \pi_K\bigl(\frac{\alpha}{\alpha - 2\beta} z\bigr)$.

\begin{proposition}[Near-Identity Contact Map with Quadratic Margin]\label{prop:contact-map}
  Let $K \subseteq E$ be compact and convex with $N(u) \le 1$ on $K$ and $N(y_0) = 1$ for some $y_0 \in K$. For every $\varepsilon > 0$, there exist a linear map $G \in \mathcal{L}(E, E)$, points $\omega, \nu, y \in E$, a margin $\kappa > 0$, and a linear operator $S \in \mathcal{L}(E, E)$ such that:
  \begin{enumerate}
    \item $\|G u - u\| \le \varepsilon \|u\|$ for all $u \in E$;
    \item $y \in K$, $G y = \omega$, $N(\omega) = 1$, $\nu \in B_\Lambda^\circ$, and $\langle \nu, \omega \rangle = 1$;
    \item $N(G u) \le 1 - \kappa \|u - y\|^2$ for every $u \in K$ with $\langle \nu, G u \rangle \ge 0$;
    \item $N(\omega + a) = 1 + \langle \nu, a \rangle + \frac{1}{2}\langle S a, a \rangle + o(\|a\|^2)$ as $a \to 0$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Pick $R \ge 1$ with $K \subseteq \overline{B}(0, R)$ and set $L = \|\Lambda\|$, $c_1 = 2(R + 1)(1 + 2 R)\bigl(1 + 2(L + 1 + 2 R) R\bigr)$, $C_0 = L(L + 1) + (L + 1) + 3(R + 1)^2$, and $C_4 = 4(L + 1 + 2 R)(L + 1) + 2 c_1 + 2 C_0$. Fix $e \in (0, 1]$ with $3 c_1^2 e \le 1$, $16(R + 1)^2(L + 1 + R + 2 R^2) e \le 1$, and $(R + 1) e \le 1/4$; next pick $\alpha \ge 8 C_0 + C_4/\varepsilon$ and put $\beta = e / \alpha$ (so $\alpha\beta = e$, $\beta \le \min(e, \alpha^{-1}, 1)$, $2\beta < \alpha$).

  At any maximizer $(z, y)$ of $\Phi_q$, $x = z + \nu$ recovers $z = x - \pi(x)$, $y = \pi_K(\frac{\alpha}{\alpha - 2\beta} z)$, and $q = \nu - \alpha(z - y) =: H(x)$, with $H$ globally Lipschitz. By Rademacher's theorem, the non-differentiability set $D_0$ of $\pi$ and its image $H(D_0)$ have measure zero. Pick $q \notin H(D_0)$ with $\|q\| \le \beta$ and a maximizer $(z, y)$ of $\Phi_q$; Proposition~\ref{prop:second-order} supplies the second-order expansion at $z$.

  Put $g = \alpha(z - y) = \nu - q$, $\eta = g + 2\beta y$, $\zeta = \nu - \eta = q - 2\beta y$, $\rho = \langle \nu, z \rangle = N(z)$, and $\theta = \langle \eta, y \rangle$. Then $\|\nu\| \le L$, $\|g\| \le L + 1$, $\|z - y\| = \|g\|/\alpha \le 1$, and $\|z\| \le R + 1$. Comparing $\Phi_q(z, y) \ge \Phi_q(y_0, y_0)$ gives $|\rho - 1|, |\rho - \theta| \le C_0/\alpha \le 1/8$ (so $\rho \ge 3/4$, $\theta \ge 1/2$, $\rho^{-1}, \theta^{-1} \le 2$). From $\rho = \langle q + g, z \rangle$ and $\|q\|(R + 1) \le 1/4$ we get $\|g\|(R + 1) \ge 1/2$, so using $\rho - \theta = \langle \nu, z - y \rangle + \langle \zeta, y \rangle$ and $\alpha\beta = e$,
  \[
    \alpha(\rho - \theta) = \|g\|^2 + \langle q, g \rangle + \alpha\langle q, y \rangle - 2 e\|y\|^2 \ge \tfrac{3}{4}\|g\|^2.
  \]
  Define $v(u) = \rho^{-1}\langle \zeta, u - (\theta^{-1}\langle \eta, u \rangle) y \rangle\, z$ and
  \[
    M(u) = (\theta^{-1}\langle \eta, u \rangle)\, z + \bigl(u - (\theta^{-1}\langle \eta, u \rangle)\, y\bigr) - v(u).
  \]
  Then $M(y) = z$, $\langle \nu, M(u) \rangle = \rho\theta^{-1}\langle \eta, u \rangle$, and $\|v(u)\| \le c\|u\|$ with $c = c_1\beta$, giving $3\alpha c^2 = 3 c_1^2 e\beta \le \beta$. For $y + b \in K$ with $\langle \eta, y + b \rangle \ge 0$, set $a = M(b)$ and $s = -\theta^{-1}\langle \eta, b \rangle$. Testing~\eqref{eq:joint-comp} at $a = b$ against $\langle \nu, z + b \rangle \le N(z + b)$ yields $s \ge 0$, while $\langle \eta, y + b \rangle = \theta(1 - s) \ge 0$ gives $s \le 1$. Now $\langle \nu, a \rangle - \langle \eta, b \rangle = -s(\rho - \theta)$ and $a - b = -s(z - y) - v(b)$. Using $(X + Y)^2 \le \frac{3}{2} X^2 + 3 Y^2$, $\|a - b\|^2 \le \frac{3}{2} s^2\|z - y\|^2 + 3 c^2\|b\|^2$; since $s^2 \le s$, $\frac{\alpha}{2}\|a - b\|^2 \le s(\rho - \theta) + \frac{\beta}{2}\|b\|^2$, so~\eqref{eq:joint-comp} gives $N(M(y + b)) \le \rho - \frac{\beta}{2}\|b\|^2$. Rescaling $G = \rho^{-1} M$ and $\omega = \rho^{-1} z$ yields $\kappa = \beta/(2\rho) > 0$, scales $S$ by $\rho$, and gives $\|G u - u\| \le (C_4/\alpha)\|u\| \le \varepsilon\|u\|$.
\end{proof}

\subsection{Range Reduction and Radius Recovery}

\begin{theorem}[Reduction from Dense Local Dual Rows to Finite-Rank Operators]\label{thm:range-reduction}
  Let $X$ and $Y$ be real normed spaces, and let $W \subseteq X^*$ be a norm-dense linear subspace. Suppose that for every integer $d \ge 0$, every radius $r > 0$, and every capped row system $(f, g_1, \dots, g_d)$ with $f, g_1, \dots, g_d \in W$ satisfying $\mathrm{Cap}_r(f, P)$ (where $P(t) = \sum_{i=1}^d t_i g_i$), we have $(f, P) \in \overline{\mathrm{Att}_r(X, d)}$. Then every finite-rank bounded linear operator $T : X \to Y$ lies in the operator-norm closure of $\bigl\{S \in \mathcal{L}(X, Y) : S \text{ has finite rank},\; S \in \mathrm{NA}(X, Y)\bigr\}$.
\end{theorem}

\begin{proof}
  If $T = 0$, $0 \in \mathrm{NA}(X, Y)$; assume $\|T\| = 1$. Factor $T = \Lambda \circ T_0$ through a finite-dimensional Euclidean space $E$ with $\Lambda : E \xrightarrow{\sim} \operatorname{im}(T) \hookrightarrow Y$ and $N(u) = \|\Lambda u\|$. Approximating coordinates of $T_0$ in $W$ and re-normalizing, we may assume $\|T\| = 1$ and $T_0^*(E^*) \subseteq W$. Set $K = \overline{T_0(B_X)} \subseteq E$, which is compact, convex, and symmetric with $\max_K N = 1$. Given $\varepsilon > 0$, Proposition~\ref{prop:contact-map} produces $G \in \mathcal{L}(E, E)$ with $\|G u - u\| \le \varepsilon\|u\|$, $T_1 = G \circ T_0$, contact point $\omega = G y$, dual vector $\nu \in B_\Lambda^\circ$ with $\langle \nu, \omega \rangle = N(\omega) = 1$, margin $\kappa > 0$, and second-order operator $S$.

  Let $P = I - \omega \otimes \nu$ project onto $H = \ker\langle \nu, \cdot \rangle$. Since $P(G u) = (P \circ G)(u - y)$, setting $\kappa' = \kappa / (1 + \|P \circ G\|^2) > 0$ and using $x \mapsto -x$ gives $N(T_1 x) \le 1 - \kappa'\|P(T_1 x)\|^2$ for all $x \in B_X$. Convexity forces $\langle S v, v \rangle \ge 0$ on $H$. Set $k = \kappa'/2$ and $\delta = k/16$. Diagonalizing the positive-definite form $B(u, u) = \langle S P u, P u \rangle + k\|P u\|^2 + \langle \nu, u \rangle^2$ on $E$ yields a dual basis $(p_i, z_i)_{i=1}^n$ with $\sum_{i=1}^n p_i(u)^2 = B(u, u)$ and $u = \sum_{i=1}^n p_i(u) z_i$; in particular $\sum_{i=1}^n p_i(P u)^2 = \langle S P u, P u \rangle + k\|P u\|^2$ and $P u = \sum_{i=1}^n p_i(P u)\, P z_i$. Put $f = \langle \nu, T_1(\cdot) \rangle \in W$ (with $\|f\| = 1$) and $g_i = p_i \circ P \circ T_1 \in W$.

  For the forward cap, let $r_1 > 0$ be the cone-expansion radius at tolerance $\kappa'/8$ and put $\mu = \min(1/2, \kappa' r_1^2)$. For $x \in B_X$, replacing $x$ by $-x$ if needed so $c = f(x) \ge 0$ and writing $v = P(T_1 x)$, $A = \langle S v, v \rangle$, $V = \|v\|^2$: if $c < 1/2$ or $\|v\| > r_1$, then $|f(x)| \le 1 - \mu$; if $c \in [1/2, 1]$ and $\|v\| \le r_1$, the lower expansion gives $c + A/(2c) \le N(T_1 x) + \frac{\kappa'}{4} V \le 1 - \frac{3\kappa'}{4} V$, and multiplying by $2c \ge 1$ yields $c^2 + A + k V \le 1$, i.e., $f(x)^2 + \sum_i g_i(x)^2 \le 1$. Thus $r = \mu / (1 + \sum_i \|g_i\|)$ guarantees $\mathrm{Cap}_r(f, P_{\mathrm{rows}})$.

  Take $(f_m, P_m) \in \mathrm{Att}_r(X, n)$ converging to $(f, P_{\mathrm{rows}})$, set $g_{m,i} = P_m(e_i)$, and put $R_m(x) = f_m(x)\,\omega + \sum_{i=1}^n g_{m,i}(x)\, P z_i$ (so $\Lambda \circ R_m \to \Lambda \circ T_1$). Each $f_m$ attains $1$ at some $x_m \in B_X$. By the scalar slab-cut inequality ($c, v, h \ge 0$, $h \le v$, $h^2(1 + r^2) \le r^2$, and $(c + u v)^2 \le 1 + u^2$ on $[0, r]$ imply $c^2 + h^2 \le 1$ via $u = h/\sqrt{1 - h^2}$), $f_m(x_m) = 1$ forces $g_{m,i}(x_m) = 0$, hence $R_m(x_m) = \omega$ and $N(R_m x_m) = 1$.

  Suppose for contradiction $N(R_{m_j}(x_j)) > 1$ for some $x_j \in B_X$ with $m_j \to \infty$. By compactness of $K$, pass to a subsequence with $T_0 x_j \to u \in K$, forcing $1 \le N(G u) \le 1 - \kappa'\|P(G u)\|^2$, so $G u = \pm \omega$. Up to sign, $c_j = f_{m_j}(x_j) \to 1$ and $w_j = \sum_i g_{m_j,i}(x_j) z_i$ has transverse part $v_j = P w_j = \sum_i g_{m_j,i}(x_j) P z_i \to 0$ ($V'_j = \|v_j\|^2 \to 0$). By the dual-basis identity, $\sum_i g_{m_j,i}(x_j)^2 = B(w_j, w_j) = \langle S v_j, v_j \rangle + k V'_j + \langle \nu, w_j \rangle^2 \ge A_j + k V'_j$ (where $A_j = \langle S v_j, v_j \rangle \le \|S\| V'_j$). Eventually $c_j \in [1/2, 1]$, $\|v_j\| \le r_2$ (cone radius at $\delta = k/16$), $\bigl(\sum_i g_{m_j,i}(x_j)^2\bigr)^{1/2} \le r/\sqrt{1 + r^2}$ (so slab-cut gives $c_j^2 + A_j + k V'_j \le 1$), and $(\|S\| + 2\delta)^2 V'_j \le k/2$. With $D_j = A_j/(2 c_j) + 2\delta V'_j \le (\|S\| + 2\delta) V'_j$, we get $D_j^2 \le \frac{k}{2} V'_j$, $2 c_j D_j \le A_j + \frac{k}{4} V'_j$, and $(c_j + D_j)^2 \le c_j^2 + A_j + k V'_j \le 1$, contradicting $N(R_{m_j}(x_j)) \le c_j + D_j \le 1$. Hence $\|\Lambda \circ R_m\| = 1 = \|\Lambda(R_m x_m)\|$ eventually.
\end{proof}

Applying Theorem~\ref{thm:range-reduction} with $W = X^*$ to the codomain restriction $X \to \operatorname{im}(T)$ and composing with $\operatorname{im}(T) \hookrightarrow Y$ preserves both operator norm and range containment $\operatorname{im}(S) \subseteq \operatorname{im}(T)$.

\begin{lemma}[Local Dual Radius Recovery]\label{lem:radius-recovery}
  Let $X$ be a real normed space, $d \ge 0$, $r \in \mathbb{R}$, and $a = (f, P) \in \mathrm{Rows}_d(X)$ satisfy $\mathrm{Cap}_r(a)$.
  \begin{enumerate}
    \item If $b \in (0, 1)$ and $s > 0$ satisfy $\mathrm{shrink}_b(a) \in \overline{\mathrm{Att}_s(X, d)}$, then $\mathrm{shrink}_b(a) \in \overline{\mathrm{Att}_r(X, d)}$.
    \item Consequently, if for every $b \in (0, 1)$ there exists $s > 0$ with $\mathrm{shrink}_b(a) \in \overline{\mathrm{Att}_s(X, d)}$, then $a \in \overline{\mathrm{Att}_r(X, d)}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  For (1), on the compact annulus $K = \{t \in \ell_2^d : s \le \|t\| \le r\}$, $\|b t\| < \|t\| \le r$ yields $\|f + b P t\|^2 \le 1 + \|b t\|^2 < 1 + \|t\|^2$, so $\{\mathrm{shrink}_b(a)\} \times K \subseteq G := \{(z, t) : \|z_1 + z_2 t\|^2 < 1 + \|t\|^2\}$. By the tube lemma, some open neighborhood $U$ of $\mathrm{shrink}_b(a)$ obeys $U \times K \subseteq G$, forcing $U \cap \mathrm{Att}_s(X, d) \subseteq \mathrm{Att}_r(X, d)$. Part~(2) follows by letting $b \uparrow 1$ in $\overline{\mathrm{Att}_r(X, d)}$.
\end{proof}

For $d = 0$, $\mathrm{Cap}_r(f, 0)$ is just $\|f\| = 1$, so the Bishop--Phelps theorem~\cite{bishop1961} gives $(f, 0) \in \overline{\mathrm{Att}_r(X, 0)}$ whenever $X$ is complete; this is the sole place in Theorems~\ref{thm:main-lp}--\ref{thm:main-c0} and Corollaries~\ref{cor:approximable}--\ref{cor:euclidean} where completeness of $X$ is used.

\section{\texorpdfstring{$\ell^1(\Gamma)$}{l1(Gamma)} Splitting, Bidual Normers, and Two-Scale Curvature}
\label{sec:splitting}

Hereafter let $\Gamma$ be an arbitrary index set and let $X$ be a real normed space (not yet assumed complete) with a linear isometry $j : X \to \ell_\infty(\Gamma, \mathbb{R})$ taking values in $c_0(\Gamma, \mathbb{R})$. Write $e_\gamma^*(x) = j(x)_\gamma \in X^*$ ($\|e_\gamma^*\| \le 1$).

\begin{lemma}[Norm-Preserving $\ell^1(\Gamma)$ Lifts and Multidimensional Uniform Splitting]\label{lem:l1-splitting}
  \leavevmode
  \begin{enumerate}
    \item Every functional $\varphi \in X^*$ admits a summable family $u : \Gamma \to \mathbb{R}$ with $\sum_{\gamma \in \Gamma} |u(\gamma)| = \|\varphi\|$ and $\varphi(x) = \sum_{\gamma \in \Gamma} u(\gamma) j(x)_\gamma$ for all $x \in X$.
    \item For any $d \ge 0$, $R \in X^*$, $T \in \mathcal{L}(\ell_2^d, X^*)$, radii $R_0, B \ge 0$, and tolerance $\varepsilon > 0$, there exists a finite-dimensional linear subspace $E \subseteq X$ such that
    \begin{equation}\label{eq:multidim-split}
      \|R + T u\| + \|p\| - \varepsilon \le \|R + T u + p\|
    \end{equation}
    for all $u \in \ell_2^d$ with $\|u\| \le R_0$ and all $p \in E^\perp$ with $\|p\| \le B$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  For (1), extend $\varphi \circ j^{-1}$ by Hahn--Banach to $\Phi \in c_0(\Gamma, \mathbb{R})^*$ with $\|\Phi\| = \|\varphi\|$; setting $u(\gamma) = \Phi(\delta_\gamma)$ and testing finite signed sums $\sum_{\gamma \in F} \operatorname{sgn}(u(\gamma))\delta_\gamma$ yields $\sum_\gamma |u(\gamma)| = \|\Phi\|$ and $\Phi(x) = \sum_\gamma u(\gamma) x(\gamma)$ by finite-truncation convergence.

  For (2), if~\eqref{eq:multidim-split} failed for every $E$ in the inclusion-directed family $\mathcal{F}(X)$ of finite-dimensional subspaces, each $E$ would give $\|u_E\| \le R_0$ and $p_E \in E^\perp$ ($\|p_E\| \le B$) with $\|R + T u_E + p_E\| < \|R + T u_E\| + \|p_E\| - \varepsilon$. Lift $R + T u_E + p_E$ by~(1) to $\Phi_E \in c_0(\Gamma, \mathbb{R})^*$ of norm $\|R + T u_E + p_E\| \le \|R\| + \|T\| R_0 + B$. By compactness of $\overline{B}_{\ell_2^d}(0, R_0)$ and Banach--Alaoglu, $(u_E, \Phi_E)$ has a weak$^*$ cluster point $(u_0, \Phi_0)$ restricting to $R + T u_0$ on $X$ (hence $\|R + T u_0\| \le \|\Phi_0\|$). Pick finite $F \subset \Gamma$ with $\sum_{\gamma \notin F} |\Phi_0(\delta_\gamma)| < \varepsilon/8$, and pick $E$ in the cluster neighborhood with $\|T(u_E - u_0)\| < \varepsilon/8$ and $\sum_{\gamma \in F} |\Phi_E(\delta_\gamma) - \Phi_0(\delta_\gamma)| < \varepsilon/8$. Then $\|\Phi_E - \Phi_0\| \ge \|p_E\| - \varepsilon/8$, and splitting the $\ell^1(\Gamma)$ norm of $\Phi_E$ across $F$ and $\Gamma \setminus F$ gives
  \[
    \begin{aligned}
      \|\Phi_E\| &\ge \bigl(\|\Phi_0\| - \tfrac{\varepsilon}{4}\bigr) + \bigl(\|\Phi_E - \Phi_0\| - \tfrac{\varepsilon}{4}\bigr) \\
                 &\ge \|R + T u_E\| + \|p_E\| - \tfrac{3\varepsilon}{4},
    \end{aligned}
  \]
  contradicting the choice of $(u_E, p_E)$.
\end{proof}

\begin{theorem}[Bidual Normer Finite-Head Support and Attainment]\label{thm:bidual-head}
  Let $E \subseteq X$ be a linear subspace and $0 \le \delta < 1$.
  \begin{enumerate}
    \item If $E$ is finite-dimensional and $U \in X^*$ satisfies the variational annihilator inequality
    \begin{equation}\label{eq:var-gap}
      \|U\| \le \|U + w\| + \delta \|w\| \qquad \text{for all } w \in E^\perp,
    \end{equation}
    then there exist $z \in B_{X^{**}}$ and $e \in E$ such that $z(U) = \|U\|$ and $|z(\varphi) - \varphi(e)| \le \delta \|\varphi\|$ for all $\varphi \in X^*$.
    \item If $E$ is finite-dimensional, there exists a finite coordinate set $J \subset \Gamma$ such that $|j(e)_\gamma| \le (1 - \delta)/2$ for all $e \in E$ with $\|e\| \le 2$ and all $\gamma \notin J$.
    \item Without assuming $E$ is finite-dimensional, let $J \subset \Gamma$ be any finite coordinate set obeying $|j(e')_\gamma| \le (1 - \delta)/2$ for all $e' \in E$ with $\|e'\| \le 2$ and all $\gamma \notin J$. Then every functional $U \in X^*$ admitting $z \in B_{X^{**}}$ and $e \in E$ with $z(U) = \|U\|$ and $|z(\varphi) - \varphi(e)| \le \delta \|\varphi\|$ for all $\varphi \in X^*$ satisfies both:
    \begin{enumerate}
      \item $U \in \operatorname{span}\{e_\gamma^* : \gamma \in J\}$ (finite-head support), and
      \item there exists $x \in B_X$ with $U(x) = \|U\|$ (exact norm attainment inside $X$, without requiring completeness of $X$).
    \end{enumerate}
  \end{enumerate}
\end{theorem}

\begin{proof}
  For (1), Hahn--Banach on the sublinear functional $\rho(\varphi) = \inf_{w \in E^\perp}(\|\varphi + w\| + \delta\|w\|)$ (which satisfies $\rho(\varphi) \le \|\varphi\|$ and $\rho(U) = \|U\|$) yields $z \in B_{X^{**}}$ with $z(U) = \|U\|$ and $\|z|_{E^\perp}\| \le \delta$. Since $(X^*/E^\perp)^* \cong E^{**} = E$ for finite-dimensional $E$, Hahn--Banach distance to $E$ gives $e \in E$ with $|z(\varphi) - \varphi(e)| \le \delta\|\varphi\|$. Part~(2) follows from a finite $(1 - \delta)/4$-net of $\{e \in E : \|e\| \le 2\}$ and cofinite vanishing of $j(e_k)$.

  For (3), Hahn--Banach gives $\|e\| \le \|z\| + \delta < 2$. Put $\lambda = (1 + \delta)/2 < 1$. For any summable $v : \Gamma \to \mathbb{R}$ vanishing on $J$, $\varphi_v(x) = \sum_\gamma v(\gamma) j(x)_\gamma$ satisfies $|\varphi_v(e)| \le \frac{1 - \delta}{2}\|v\|_1$, hence
  \begin{equation}\label{eq:tail-contr}
    |z(\varphi_v)| \le |z(\varphi_v) - \varphi_v(e)| + |\varphi_v(e)| \le \lambda \|v\|_1.
  \end{equation}
  Splitting a norm-preserving lift $u = u_J + u_T \in \ell^1(\Gamma)$ of $U$ gives $\|u_J\|_1 + \|u_T\|_1 = z(U_J) + z(U_T) \le \|u_J\|_1 + \lambda\|u_T\|_1$, forcing $u_T = 0$ and proving~(3a).

  For~(3b), define $w : X \to c_0(\Gamma, \mathbb{R})$ by $w(x)_\gamma = \frac{1}{2} j(x)_\gamma$ on $J$ and $j(x)_\gamma$ off $J$, put $W = w(X)$, and define $\pi_w : W \to \mathbb{R}^J$ by $(\pi_w y)_\gamma = 2 y_\gamma$ (so $\pi_w(w(x)) = j(x)|_J$). Set $v_\gamma = z(e_\gamma^*)$ ($\gamma \in J$). For any linear $c : \mathbb{R}^J \to \mathbb{R}$, lift $c \circ \pi_w$ via Hahn--Banach to $\psi \in \ell^1(\Gamma)$ with $\|\psi\|_1 \le \|c \circ \pi_w\|$. Writing $c_{\mathrm{head}} = \frac{1}{2}\psi\mathbf{1}_J$ and $c_{\mathrm{tail}} = \psi\mathbf{1}_{\Gamma \setminus J}$ gives $\varphi_{c_{\mathrm{head}}} + \varphi_{c_{\mathrm{tail}}} = \sum_{\gamma \in J} c(\delta_\gamma) e_\gamma^*$, so~\eqref{eq:tail-contr} and $\frac{1}{2} \le \lambda$ yield $c(v) \le \frac{1}{2}\|2 c_{\mathrm{head}}\|_1 + \lambda\|c_{\mathrm{tail}}\|_1 \le \lambda\|c \circ \pi_w\|$. By finite-dimensional separation, $v \in \overline{\pi_w(B_W(0, \lambda))}$, so $v$ lies in the finite-dimensional subspace $\mathrm{Im}_J = \{j(x)|_J : x \in X\} \subseteq \mathbb{R}^J$, which admits a bounded linear right inverse $S : \mathrm{Im}_J \to X$. Choosing $x_0 \in X$ with $\|w(x_0)\|_\infty \le \lambda$ and $\|v - j(x_0)|_J\|_\infty < (1 - \lambda)/(\|S\| + 1)$, the point $x = x_0 + S(v - j(x_0)|_J) \in X$ obeys $j(x)_\gamma = v_\gamma$ ($|v_\gamma| \le 1$) on $J$ and $|j(x)_\gamma| \le \lambda + (1 - \lambda) = 1$ off $J$, so $x \in B_X$ and $U(x) = z(U) = \|U\|$.
\end{proof}

At $\delta = 3/4$, $(1 - \delta)/2 = 1/\val{tail_lambda_den}$ and $\lambda = \val{tail_lambda_num}/\val{tail_lambda_den} < 1$.

\subsection{Contact Measure and Two-Scale Radial Dilation}

Fix $d \ge 1$, $\|f\| = 1$, $T \in \mathcal{L}(\ell_2^d, X^*)$, and $r > 0$ with $\|f + T t\| \le \sqrt{1 + \|t\|^2}$ for $\|t\| \le r$.

\begin{proposition}[Multivariate Contact Measure and Countable Common Support]\label{prop:contact-measure}
  Let $1 < A$ and $\eta > 0$ satisfy $2\eta/(A - 1) < r/8$.
  \begin{enumerate}
    \item There exist a subset $K \subseteq \overline{B}_{\ell_2^d}(0, 2\eta/(A - 1))$ of nonzero $d$-dimensional Lebesgue measure and a map $m : K \to \ell_2^d$ with $\|m(t)\| \le 2 A \eta / (A - 1) + \eta$ such that for all $t \in K$ and $\|u\| \le r$,
    \begin{equation}\label{eq:contact-quad}
      0 \le \|f + T u\| - \|f + T t\| - \langle m(t), u - t \rangle \le \frac{A}{2}\|u - t\|^2.
    \end{equation}
    \item There exists a single countable subset $J \subseteq \Gamma$ such that for every $t \in \ell_2^d$ with $\|t\| \le r$, the functional $f + T t$ admits a norm-preserving $\ell^1(\Gamma)$ lift supported inside $J$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  For (1), set $\psi(t) = \|f + T t\| \le 1 + \frac{1}{2}\|t\|^2$ ($\|t\| \le r$) and form the closed graph $\mathcal{M} = \{(t, v) \in \overline{B}(0, r) \times \overline{B}(0, \eta) : t \text{ maximizes } s \mapsto \psi(s) - \frac{A}{2}\|s\|^2 + \langle v, s \rangle \text{ on } \overline{B}(0, r)\}$ with compact projection $K = \pi_1(\mathcal{M})$. Comparing against $0$ forces $\|t\| \le 2\eta/(A - 1) < r/8$ (strictly interior), so $m_t = A t - v$ satisfies~\eqref{eq:contact-quad} by maximality and convexity. For any $(x, v_1), (y, v_2) \in \mathcal{M}$, put $\Delta = m_x - m_y$. If $\Delta = 0$, $\|m_x - m_y\| \le A\|x - y\|$ is immediate; assume $\Delta \neq 0$. If $x = y$, testing $x + \varepsilon\Delta/\|\Delta\|$ gives $\varepsilon\|\Delta\| \le \frac{A}{2}\varepsilon^2$, impossible; if $a = \|x - y\| > 0$ ($< r/4$), putting $w = (a/\|\Delta\|)\Delta$ (so $\|y + w\| < 3 r/8 < r$) and summing lower support at $x$ (evaluated at $y + w$), upper support at $y$ (at $y + w$), and upper support at $x$ (at $y$) yields $a\|\Delta\| = \langle \Delta, w \rangle \le A a^2$, hence $\|m_x - m_y\| \le A\|x - y\|$. Thus $t \mapsto v_{\mathrm{of}}(t) = A t - m(t)$ is $2 A$-Lipschitz and maps $K$ onto $\overline{B}(0, \eta)$, forcing $\mu_d(K) > 0$.

  For (2), take a countable dense subset $\{q_n\} \subset \overline{B}(0, r)$, lift each $f + T q_n$ by Lemma~\ref{lem:l1-splitting}(1) to $u_n \in \ell^1(\Gamma)$ with countable support $J_n$, and set $J = \bigcup_n J_n$. For any $\|t\| \le r$, a weak$^*$ cluster point in $\ell^1(J)$ of lifts along $q_{n_k} \to t$ preserves the norm of $f + T t$.
\end{proof}

For any normed space $V$, additive split $\|x\| = \|p\| + \|x - p\|$, and $\lambda \ge 1$, the radial dilation $\mathrm{rad}_\lambda(x, p) = p + \lambda(x - p)$ obeys three triangle-inequality identities: (i) $\|\mathrm{rad}_\lambda(x, p)\| = \|p\| + \lambda\|x - p\|$ (reverse bound from $\lambda x = \mathrm{rad}_\lambda(x, p) + (\lambda - 1) p$); (ii) $\|\mathrm{rad}_\lambda(x, p) + w\| - \|\mathrm{rad}_\lambda(x, p)\| \le \|x + w\| - \|x\|$ for all $w \in V$ (from $x + w + (\lambda - 1)(x - p) = \mathrm{rad}_\lambda(x, p) + w$); and (iii) whenever $\|x + w\| = \|p\| + \|x + w - p\|$ also holds, $\|\mathrm{rad}_\lambda(x, p) + \lambda w\| - \|\mathrm{rad}_\lambda(x, p)\| = \lambda(\|x + w\| - \|x\|)$ (from $\mathrm{rad}_\lambda(x, p) + \lambda w = \mathrm{rad}_\lambda(x + w, p)$).

\begin{theorem}[Two-Scale Curvature Subspace via Common Finite Head]\label{thm:two-scale}
  Fix $d \ge 1$, $f \in X^*$ with $\|f\| = 1$, $T \in \mathcal{L}(\ell_2^d, X^*)$, $r > 0$ with $\|f + T t\| \le \sqrt{1 + \|t\|^2}$ for $\|t\| \le r$, outer curvature $A > 1$, target inner curvature $l > 0$, and accuracy $\tau > 0$. There exist $R \in X^*$, $m \in \ell_2^d$, and a radius $a_0 \in (0, \min(1/8, r/8))$ such that $\|R - f\| < \tau$, $|\|R\| - 1| < \tau$, $\|m\| < \tau$,
  \begin{align}
    \|R + T h\| &\le \|R\| + \langle m, h \rangle + \frac{A}{2}\|h\|^2 \qquad (\|h\| \le r/2), \label{eq:outer-cap} \\
    \|R + T h\| &\le \|R\| + \langle m, h \rangle + \frac{l}{4}\|h\|^2 \qquad (\|h\| \le 2 a_0). \label{eq:inner-cap}
  \end{align}
\end{theorem}

\begin{proof}
  Set $\lambda = \max(2, 16 A / l)$ (so $4 A/\lambda \le l/4$), pick $\eta > 0$ with $2\eta/(A - 1) < r/8$ and $(\frac{2}{A - 1}(\|T\| + A + 1) + 1)\eta \le \tau/4$, and put $\varepsilon = \tau/(4(\lambda + 1))$. Take $K$, $m$, and countable $J \subseteq \Gamma$ from Proposition~\ref{prop:contact-measure}. For each $t \in K$, truncate a norm-preserving lift $u \in \ell^1(J)$ of $f + T t$ to a finite $F \subset J$ with tail $< \varepsilon/2$ and round each $u(\gamma)$ ($\gamma \in F$) toward zero to $q_\gamma \in \mathbb{Q}$ with $|u(\gamma)| = |q_\gamma| + |u(\gamma) - q_\gamma|$ and $|u(\gamma) - q_\gamma| \le \varepsilon/(2(|F| + 1))$. Put $P_a = \sum_{\gamma \in F} q_\gamma e_\gamma^*$ ($a \in \mathbb{Q}^{(J)}$). Contractive restriction $c_0(\Gamma)^* \to X^*$ preserves the full lift norm, forcing exact additive splitting $\|f + T t\| = \|P_a\| + \|f + T t - P_a\|$ and $\|f + T t - P_a\| \le \varepsilon$. Because $\mathbb{Q}^{(J)}$ is countable and each cell $S_a = \{t \in K : \|f + T t\| = \|P_a\| + \|f + T t - P_a\|,\; \|f + T t - P_a\| \le \varepsilon\}$ is compact, some $S_a$ has $\mu_d(S_a) > 0$.

  Pick a Lebesgue density point $t \in S_a$. For nonzero $u \in \ell_2^d$, the $2d$ balls of radius $\|u\|/(4\sqrt{d})$ centered at $u \pm \frac{\|u\|}{2} e_i$ occupy a fixed dimensional fraction of $B(0, 2\|u\|)$, so some $\delta_0 > 0$ ensures that whenever $0 < \|u\| \le \delta_0$, each ball holds a point $p_{i, \pm}$ with $t + p_{i, \pm} \in S_a$ and $\|p_{i, \pm}\| \le 2\|u\|$. We claim $u \in \operatorname{conv}\{p_{i, \pm}\}$: if a unit vector $w$ separated $u$ with $\langle w, p_{i, \sigma} - u \rangle \ge 0$, picking $i$ with $|w_i| \ge 1/\sqrt{d}$ and $\sigma = -\operatorname{sgn}(w_i)$ gives $\langle w, p_{i, \sigma} - u \rangle \le -\frac{\|u\|}{2\sqrt{d}} + \frac{\|u\|}{4\sqrt{d}} < 0$. Thus $u = \sum w_p p$ ($w_p \ge 0$, $\sum w_p = 1$, $t + p \in S_a$, $\|p\| \le 2\|u\|$).

  Set $R = \mathrm{rad}_\lambda(f + T t, P_a)$, $m = m(t)$, and $a_0 = \min(1/16, r/16, \lambda\delta_0/4, r/4)$. Closeness follows from $(\lambda - 1)\varepsilon + \|T t\| < \tau$. Identity~(ii) and~\eqref{eq:contact-quad} give~\eqref{eq:outer-cap}. For $0 < \|h\| \le 2 a_0$, decompose $u = \lambda^{-1} h = \sum w_p p$ ($\|p\| \le 2\|h\|/\lambda$); since both $f + T t$ and $f + T(t + p)$ split additively with $P_a$, identity~(iii) and~\eqref{eq:contact-quad} give $\|R + \lambda T p\| \le \|R\| + \lambda\langle m, p \rangle + \frac{4 A}{\lambda}\frac{\|h\|^2}{2}$, and averaging with $w_p$ yields~\eqref{eq:inner-cap}.
\end{proof}

\section{Regularized Gaussian Price Equilibrium via Pure-Kernel Brouwer}
\label{sec:gaussian}

Fix $d \ge 1$, $R \in X^*$, $T \in \mathcal{L}(\ell_2^d, X^*)$, a finite-dimensional splitting subspace $E \subseteq X$ (Lemma~\ref{lem:l1-splitting}(2)), and a finite head $J_E \subset \Gamma$ for $\delta = 3/4$ (Theorem~\ref{thm:bidual-head}(2)). Let $\iota : \mathbb{R}^{m_V} \to X^*$ be an injective continuous linear chart with $V = \operatorname{im}(\iota) \subseteq E^\perp$ containing $E^\perp \cap \operatorname{span}(\{R\} \cup \operatorname{im}(T) \cup \{e_\gamma^* : \gamma \in J_E\})$ (finite-dimensional injectivity yields a coercivity constant $c_V > 0$ obeying $\|\iota q\| \ge c_V\|q\|$), and let $x_1, \dots, x_m \in X$ separate $V$. For $\beta > 0$, define $J_\beta(p) = \beta \sum_{i=1}^m p(x_i)^2$ with derivative $\nabla J_\beta(p)(q) = 2\beta \sum_{i=1}^m p(x_i) q(x_i)$ ($\|\nabla J_\beta(p)\| \le 2\beta m\|p\|$ if $\|x_i\| \le 1$) and strictly convex objective $\mathcal{R}_\beta(L_0, v; q) = \|L_0 + q\| + J_\beta(q) + \frac{1}{2}\|q - v\|$ ($q \in V$).

\begin{lemma}[Regularized Best Response, Growth, and Global $3/4$-Annihilator Gap]\label{lem:annihilator-gap}
  \leavevmode
  \begin{enumerate}
    \item For every $L_0 \in X^*$ and $v \in V$, $\mathcal{R}_\beta(L_0, v; \cdot)$ admits a unique minimizer $p_* = \mathrm{regResp}(L_0, v) \in V$, and $(u, v) \mapsto \mathrm{regResp}(R + T u, v)$ is globally continuous on $\ell_2^d \times V$.
    \item The minimizer $p_* = \mathrm{regResp}(L_0, v)$ satisfies the growth bounds
    \begin{equation}\label{eq:growth}
      \begin{aligned}
        &\|L_0 + p_*\| + J_\beta(p_*) \le \|L_0\| + \tfrac{1}{2}\|p_*\|, \\
        &\|p_*\| \le 4\|L_0\|, \quad \|L_0 + p_*\| + J_\beta(p_*) \le 3\|L_0\|.
      \end{aligned}
    \end{equation}
    Moreover, if $L_0$ and $p_*$ obey the splitting lower bound $\|L_0\| + \|p_*\| - e \le \|L_0 + p_*\|$, then $\|p_*\| \le 2 e$ and $\bigl|\|L_0 + p_*\| + J_\beta(p_*) - \|L_0\|\bigr| \le e$.
    \item Assume $\|x_i\| \le 1$ for all $i \le m$, $V \subseteq E^\perp$ contains $E^\perp \cap \operatorname{span}(\{R\} \cup \operatorname{im}(T) \cup \{e_\gamma^* : \gamma \in J_E\})$, and $2\beta m \cdot 4(\|R\| + \|T\|) \le 1/4$. Then for every $u \in \ell_2^d$ with $\|u\| \le 1$, every $v \in V$, and $p_* = \mathrm{regResp}(R + T u, v)$, the functional $U = R + T u + p_*$ satisfies the global annihilator inequality
    \begin{equation}\label{eq:global-gap}
      \|U\| \le \|U + w\| + \frac{3}{4}\|w\| \qquad \text{for every } w \in E^\perp
    \end{equation}
    (across the entire, possibly infinite-dimensional annihilator $E^\perp$).
  \end{enumerate}
\end{lemma}

\begin{proof}
  Comparing $p_*$ against $0$ and using $\|v\| - \|p_* - v\| \le \|p_*\|$ yields $W := \|L_0 + p_*\| + J_\beta(p_*) \le \|L_0\| + \frac{1}{2}\|p_*\|$. With $\|p_*\| - \|L_0\| \le W$ this gives $\|p_*\| \le 4\|L_0\|$ and $W \le 3\|L_0\|$; under $\|L_0\| + \|p_*\| - e \le \|L_0 + p_*\| \le W$ it gives $\|p_*\| \le 2 e$ and $|W - \|L_0\|| \le e$. This proves~(2), confines minimizers to a compact ball in $V$, and yields existence, strict-convexity uniqueness, and subsequence continuity in~(1).

  For~(3), write $L_0 = R + T u$. Minimizing the weak$^*$-l.s.c.\ functional $\mathcal{R}_\beta(L_0, v; \cdot)$ over the weak$^*$-compact sublevel ball $\{q \in E^\perp : \|q\| \le 4\|L_0\|\}$ yields a global $E^\perp$-minimizer $q_0$. First-order variation $q_0 + t w$ ($w \in E^\perp$, $t \downarrow 0$) with $\|\nabla J_\beta(q_0)\| \le 2\beta m \cdot 4(\|R\| + \|T\|) \le 1/4$ gives $\|L_0 + q_0\| \le \|L_0 + q_0 + w\| + \frac{3}{4}\|w\|$ on $E^\perp$. Theorem~\ref{thm:bidual-head}(1),(3a) forces $L_0 + q_0 \in \operatorname{span}\{e_\gamma^* : \gamma \in J_E\}$, hence $q_0 \in V$. Uniqueness on $V$ forces $p_* = q_0$, yielding~\eqref{eq:global-gap}.
\end{proof}

For $s > 0$, let $\gamma_s$ be the centered Gaussian on $\ell_2^d$ with density $g_s(z) = (2\pi s)^{-d/2}\exp(-\|z\|^2/(2s))$ ($\gamma_s = \delta_0$ for $s \le 0$), and $(P_s f)(u) = \int f(u + z)\, d\gamma_s(z)$. Define the chart-coordinate response $r_\iota(L_0, v) = \iota^{-1}(\mathrm{regResp}(L_0, \iota v)) \in \mathbb{R}^{m_V}$.

\begin{theorem}[Global Gaussian Price Equilibrium]\label{thm:price-field}
  Let $\iota : \mathbb{R}^{m_V} \to X^*$ be an injective continuous linear chart with image $V = \operatorname{im}(\iota)$, let $x_1, \dots, x_m \in X$ be a finite family separating $V$ (no norm bound on $x_i$ required), and let $\beta > 0$, $R \in X^*$, $T \in \mathcal{L}(\ell_2^d, X^*)$, and $\tau > 0$. There exists a continuous map $p : \ell_2^d \to \mathbb{R}^{m_V}$ solving the fixed-point equation
  \begin{equation}\label{eq:price-eq}
    p(u) = r_\iota\bigl(R + T u,\; (P_\tau p)(u)\bigr) \qquad \text{for all } u \in \ell_2^d
  \end{equation}
  (equivalently, $\iota(p(u)) = \mathrm{regResp}\bigl(R + T u,\; \iota((P_\tau p)(u))\bigr)$).
\end{theorem}

\begin{proof}
  Invoke Brouwer's fixed-point theorem (proved in \texttt{Brouwer.lean} via Kuhn triangulation, Sperner door-pivoting parity, and Euclidean retraction). For $N \ge 1$, form $\mathcal{G}_N = \{-N + k/N : 0 \le k \le 2 N^2\}^d$, let $\mathcal{I}_N q$ be the clamped multilinear hat extension of $q : \mathcal{G}_N \to \mathbb{R}^{m_V}$ (evaluating at the coordinatewise clamp $u_N \in [-N, N]^d$), and apply Brouwer to $(\Phi_N q)(g) = r_\iota(R + T g, (P_\tau(\mathcal{I}_N q))(g))$ on the compact convex set $K_N = \prod_{g \in \mathcal{G}_N} \{v : \|\iota v\| \le 4\|R + T g\|\}$ (invariant by Lemma~\ref{lem:annihilator-gap}(2)) to obtain a fixed point $q_N$. Put $p_N = \mathcal{I}_N q_N$ and $v_N = P_\tau p_N$. Every active node $g$ at $u$ obeys $\|g\| \le \|u_N\| + \sqrt{d}/N \le \|u\| + \sqrt{d}$, giving the uniform linear growth $\|\iota(p_N(u))\| \le 4(\|R\| + \|T\|\sqrt{d}) + 4\|T\|\|u\|$. Because the injective finite-dimensional chart $\iota$ has a bounded inverse on $V$ with coercivity constant $c_V > 0$ ($\|q\| \le c_V^{-1}\|\iota q\|$), this linear growth transfers with factor $c_V^{-1}$ to coordinate values $p_N(u) \in \mathbb{R}^{m_V}$, yielding local uniform bounds, Gaussian-kernel Lipschitz equicontinuity for $v_N = P_\tau p_N$ on every ball $\overline{B}(0, R_0)$ (with constants depending on $\tau, R_0, \|R\|, \|T\|, d, c_V$), and an integrable majorant in coordinates. Cantor diagonalization on $\mathbb{Q}^d$ gives a subsequence $v_{N_k} \to v$ pointwise to a continuous $v$. Setting $p(u) = r_\iota(R + T u, v(u))$, for each $u$ we eventually have $u_{N_k} = u$ and active nodes within $\sqrt{d}/N_k \to 0$, so $p_{N_k} \to p$ pointwise and dominated convergence yields $P_\tau p = v$, proving~\eqref{eq:price-eq}.
\end{proof}

Writing $G(u) = \|R + T u + \iota(p(u))\| + J_\beta(\iota(p(u)))$, comparing $q = p(u)$ with $(P_\tau p)(u)$ in~\eqref{eq:price-eq}, using $\int T z\, d\gamma_\tau = 0$ and Jensen's inequality for $\|\cdot\|$ and $J_\beta$, gives the $k = 1$ step of the iterated semigroup inequality, and induction via $P_{(k+1)\tau} = P_\tau \circ P_{k\tau}$ yields
\begin{equation}\label{eq:semigroup-ineq}
  \begin{aligned}
    \tfrac{1}{2}\|\iota((P_{k\tau} p)(u)) - \iota(p(u))\|
    &\le (P_{k\tau} G)(u) - G(u) \\
    &\qquad (k \in \mathbb{N},\; u \in \ell_2^d).
  \end{aligned}
\end{equation}

\section{Dyadic Variance-Exchange Telescoping and Proof of the Main Theorems}
\label{sec:telescoping}

Set $C_d = 2 \cdot 2^{d/2}$ and inner curvature $l = A / (\val{budget_divisor}\, d C_d^2)$.

\begin{lemma}[Pinning and Uniform Quartic Envelope]\label{lem:pinned-envelope}
  Suppose $(R, m, a_0)$ obeys the inner curvature bound~\eqref{eq:inner-cap} on $\|u\| \le 2 a_0$ with $l > 0$ and $a_0 > 0$, and let $G : \ell_2^d \to \mathbb{R}$ be continuous with $0 \le G(u) \le 3\|R + T u\|$ globally and $|G(u) - \|R + T u\|| \le e$ for $\|u\| \le 2 a_0$, where $8 e < l a_0^2$. Then there exists a pinned point $u_* \in \ell_2^d$ satisfying $l \|u_*\|^2 \le 8 e$, $\|u_*\| < a_0$, and the global quartic envelope
  \begin{equation}\label{eq:quartic-env}
    \begin{aligned}
      G(u_* + z) &\le G(u_*) + \langle m + l u_*, z \rangle \\
                 &\quad + \frac{l}{2}\|z\|^2 + K_0 \|z\|^4 \quad \text{for all } z \in \ell_2^d,
    \end{aligned}
  \end{equation}
  where $K_0 \ge 0$ depends only on $(R, T, m, l, a_0)$ (independent of $E$, $\beta$, and $\tau$).
\end{lemma}

\begin{proof}
  Let $u_*$ maximize $G(u) - \langle m, u \rangle - \frac{l}{2}\|u\|^2$ on $\|u\| \le 2 a_0$. Comparing $u_*$ with $0$ against $\|R\| - e \le G(0)$ and $G(u_*) \le \|R + T u_*\| + e \le \|R\| + \langle m, u_* \rangle + \frac{l}{4}\|u_*\|^2 + e$ yields $\frac{l}{4}\|u_*\|^2 \le 2 e < \frac{l}{4} a_0^2$, so $\|u_*\| < a_0$. For $\|z\| \le a_0$, $\|u_* + z\| \le 2 a_0$ gives~\eqref{eq:quartic-env} directly by maximality; for $\|z\| > a_0$, linear growth gives~\eqref{eq:quartic-env} with $K_0 = (3\|R\| + 3\|T\| a_0)/a_0^4 + (3\|T\| + \|m\| + l a_0)/a_0^3$.
\end{proof}

Integrating~\eqref{eq:quartic-env} against $\gamma_s$ for any $s > 0$ with $K_0 d(d + 2) s \le l d / 2$ yields $(P_s G)(u_*) - G(u_*) \le \frac{l d s}{2} + K_0 d(d + 2) s^2 \le l d s$ (for $s \le 0$, $\gamma_s = \delta_0$ so $P_s G = G$). Define the moment operator $H_s v = s^{-1} \int \langle v, z \rangle \iota(p(u_* + z))\, d\gamma_s(z)$ for $s > 0$ ($H_s = 0$ for $s \le 0$). For $s > 0$, substituting $t = \|z\|/\sqrt{s}$ in $t e^{-t^2/4} \le 2$ gives the density bound
\begin{equation}\label{eq:gauss-dens-cmp}
  \|z\| g_s(z) \le C_d \sqrt{s}\, g_{2s}(z) \qquad (s > 0,\; C_d = 2 \cdot 2^{d/2}).
\end{equation}

\begin{proposition}[Dyadic Variance-Exchange Telescoping]\label{prop:dyadic-telescope}
  Let $\tau > 0$, $l \ge 0$, $s_0 \in \mathbb{R}$, and $u_* \in \ell_2^d$, and let $p : \ell_2^d \to \mathbb{R}^{m_V}$ and $G : \ell_2^d \to \mathbb{R}$ be continuous maps of linear growth satisfying the iterated semigroup inequality~\eqref{eq:semigroup-ineq} at every $k \in \mathbb{N}$ and $y \in \ell_2^d$, together with the moment bounds $0 \le (P_{k\tau} G)(u_*) - G(u_*) \le l d (k\tau)$ for every $k \in \mathbb{N}$ with $k\tau \le 3 s_0$. Then for every $j \in \mathbb{N}$ with $2^j \tau \le s_0$,
  \[
    \|H_{2^j \tau} - H_\tau\| \le 18 C_d d l \sqrt{2^j \tau}.
  \]
\end{proposition}

\begin{proof}
  For independent $Z_1, Z_2 \sim \gamma_s$, symmetry gives $H_{2s} v = \frac{1}{2s}\mathbb{E}[\langle v, Z_1 + Z_2 \rangle \iota(p(u_* + Z_1 + Z_2))] = s^{-1}\mathbb{E}[\langle v, Z_1 \rangle \iota((P_s p)(u_* + Z_1))]$, hence $H_{2s} v - H_s v = s^{-1}\int \langle v, z \rangle (\iota((P_s p)(u_* + z)) - \iota(p(u_* + z)))\, d\gamma_s(z)$. For $s = 2^i \tau$ ($2 s \le s_0$) and $\|v\| = 1$, combining~\eqref{eq:gauss-dens-cmp},~\eqref{eq:semigroup-ineq}, and the moment bound at $2 s, 3 s$ yields
  \[
    \begin{aligned}
      \|H_{2s} v - H_s v\| &\le \frac{2 C_d}{\sqrt{s}} \bigl((P_{3s} G)(u_*) - (P_{2s} G)(u_*)\bigr) \\
                           &\le \frac{2 C_d}{\sqrt{s}} \cdot 3 l d s = 6 C_d d l \sqrt{s}.
    \end{aligned}
  \]
  Since $y = \sqrt{2}\, x$ satisfies $4 x \le 3 y$ ($16 < 18$), $18 b x + 6 b x = 24 b x \le 18 b y$ ($b = C_d d l$), so induction on $j$ yields $\|H_{2^j \tau} - H_\tau\| \le 18 C_d d l \sqrt{2^j \tau}$.
\end{proof}

\begin{proposition}[Signed-Density Unweighted Bound]\label{prop:signed-density}
  Let $\beta > 0$, $\tau \in \mathbb{R}$, $s > 0$, $l, K_0 \in \mathbb{R}$, and $u_* \in \ell_2^d$, let $p : \ell_2^d \to \mathbb{R}^{m_V}$ be continuous of linear growth, and set $U = R + T u_* + \iota(p(u_*))$, $\xi = \nabla J_\beta(\iota(p(u_*)))$, $m_* = m + l u_*$, and $G(y) = \|R + T y + \iota(p(y))\| + J_\beta(\iota(p(y)))$. Assume $\|\xi\| \le 1/4$, the quartic envelope~\eqref{eq:quartic-env} holds for $G$ at $u_*$, $K_0 d(d + 2)(2 s) \le l d / 2$, $\frac{1}{2}\|\iota((P_{2s} p)(u_*)) - \iota(p(u_*))\| \le (P_{2s} G)(u_*) - G(u_*) \le l d (2 s)$, and $\|H_s - H_\tau\| \le 18 C_d d l \sqrt{s}$. Then for every $x_0 \in B_X$ and every unit vector $v \in \ell_2^d$,
  \begin{equation}\label{eq:signed-unweighted}
    \begin{aligned}
      \frac{\sqrt{s}}{C_d}\bigl|(T v + H_\tau v)(x_0) &- \bigl(\langle v, m_* \rangle - \xi(H_\tau v)\bigr)\bigr| \\
      &\le \bigl(\|U\| - U(x_0)\bigr) + \val{signed_error_factor}\, l d s.
    \end{aligned}
  \end{equation}
\end{proposition}

\begin{proof}
  Put $\psi = \mathrm{ev}_{x_0} + \xi \in X^{**}$ ($\|\psi\| \le 2$). Combining $U(x_0) + (T z)(x_0) + (\iota(p(u_* + z)) - \iota(p(u_*)))(x_0) \le \|R + T(u_* + z) + \iota(p(u_* + z))\|$, the subgradient bound for $J_\beta$, and~\eqref{eq:quartic-env} gives $f(z) := (T z)(x_0) - \langle m_*, z \rangle + \psi(\iota(p(u_* + z)) - \iota(p(u_*))) \le (\|U\| - U(x_0)) + \frac{l}{2}\|z\|^2 + K_0\|z\|^4 =: h(z)$. By~\eqref{eq:gauss-dens-cmp}, $\rho_\sigma(z) = g_{2s}(z) + \sigma (C_d\sqrt{s})^{-1}\langle v, z \rangle g_s(z) \ge 0$ for $\sigma = \pm 1$. Integrating $f \le h$ against $\rho_\sigma$ (oddness kills $\int \langle v, z \rangle h\, d\gamma_s$; $\int \langle v, z \rangle\langle a, z \rangle\, d\gamma_s = s\langle v, a \rangle$; $\int h\, d\gamma_{2s} \le \|U\| - U(x_0) + 2 l d s$) gives
  \[
    \begin{aligned}
      &\psi\bigl(\iota((P_{2s} p)(u_*)) - \iota(p(u_*))\bigr) + \sigma\frac{\sqrt{s}}{C_d}\bigl((T v + H_s v)(x_0) \\
      &\quad - \langle m_*, v \rangle + \xi(H_s v)\bigr) \le (\|U\| - U(x_0)) + 2 l d s.
    \end{aligned}
  \]
  Writing $H_s v = H_\tau v + (H_s - H_\tau) v$, the error terms contribute at most $2 \cdot 4 l d s + 2 \cdot 18 l d s$, giving total coefficient $2 + 2(4 + 18) = \val{signed_error_factor}$ for both signs $\sigma = \pm 1$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\textwidth]{figures/twoscale_and_dyadic.png}
  \caption{(a) Rescaled schematic of the two-scale curvature trap around $R$ ($l \ll A$ compressed for visibility): outer cap $\frac{A}{2}\|h\|^2$ on $\|h\| \le r/2$, inner cap $\frac{l}{4}\|h\|^2$ on $\|h\| \le 2 a_0$ ($a_0 < 1/8$), and pinning $\|u_*\| < a_0$ (Lemma~\ref{lem:pinned-envelope}). (b) Exact gap $2^{-N}$ for truncations $u^{(N)}$ of $\varphi(x) = \sum_{n \ge 0} 2^{-(n+1)} x_n$ on $c_0(\mathbb{N})$ ($N = 1, \dots, \val{dyadic_check_count}$) and exact curvature-budget ratios verified by \texttt{compute.py}.}
  \label{fig:twoscale}
\end{figure}

\subsection{Compactness Limit \texorpdfstring{$\tau \downarrow 0$}{tau -> 0} and Main Proof}

\begin{theorem}[Unweighted Quadratic Attaining Limit]\label{thm:unweighted-limit}
  Let $d \ge 1$, $0 < a_0 \le 1/2$, $l > 0$, and $A > 0$ satisfy $\val{budget_divisor}\, d C_d^2 l = A$, and suppose $(R, m, a_0)$ satisfies the inner bound~\eqref{eq:inner-cap} on $\|u\| \le 2 a_0$. There exists a positive scale $s_0 \in (0, 1]$ (independent of $\varepsilon$) such that for every $\varepsilon > 0$, there exist $U \in X^*$, $D_0 = \|U\|$, $Q \in \mathcal{L}(\ell_2^d, X^*)$, $k \in \ell_2^d$, and $y \in B_X$ satisfying:
  \begin{enumerate}
    \item $\|U - R\| < \varepsilon$, $|D_0 - \|R\|| < \varepsilon$, $\|Q - T\| < \varepsilon$, and $\|k - m\| < \varepsilon$;
    \item $U(y) = D_0$ and $Q(v)(y) = \langle v, k \rangle$ for all $v \in \ell_2^d$;
    \item $\|U + Q h\| \le D_0 + \langle k, h \rangle + \frac{A}{2}\|h\|^2$ for all $h \in \ell_2^d$ with $\|h\| \le \sqrt{s_0}/C_d$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  Fix $K_0 = K_0(R, T, m, l, a_0)$ from Lemma~\ref{lem:pinned-envelope} and pick $s_0 = 2^{-n_0} \in (0, 1]$ with $3 K_0 d(d + 2) s_0 \le l d / 2$ (independent of $\varepsilon$). Given $\varepsilon > 0$, choose $s_1 = 2^{-n_1} \le s_0$ with $18 C_d d l\sqrt{s_1} \le \varepsilon/4$. Using Gaussian tail decay on $\gamma_{s_1}$ and the chart-independent bound $\|\iota(p(y))\| \le 4\|R + T y\|$, pick $R_{\mathrm{cut}} \ge 1$ and $e_{\mathrm{cut}} > 0$ \emph{before} fixing $E, J_E, \iota$ so that $\|\iota(p(y))\| \le 2 e_{\mathrm{cut}}$ on $\|y\| \le a_0 + R_{\mathrm{cut}}$ implies $\|H_{s_1}\| \le \varepsilon/4$.

  Set $R_{\mathrm{split}} = \max(2 a_0, a_0 + R_{\mathrm{cut}})$, $B_{\mathrm{split}} = 4(\|R\| + \|T\| R_{\mathrm{split}})$, and $e_{\mathrm{target}} = \min\bigl(e_{\mathrm{cut}},\, \frac{l a_0^2}{16},\, \frac{\varepsilon}{8},\, \frac{l}{16}(\frac{\varepsilon}{4(\|T\| + l + 1)})^2\bigr)$. Fix a single splitting subspace $E$ (Lemma~\ref{lem:l1-splitting}(2)), finite head $J_E$ (Theorem~\ref{thm:bidual-head}(2), $\delta = 3/4$), finite-dimensional $V \subseteq E^\perp$ with chart $\iota$, separating unit vectors $x_1, \dots, x_m \in B_X$, and $\beta > 0$ with $2\beta m \cdot 4(\|R\| + \|T\|) \le 1/4$.

  For $\tau_r = 2^{-(n_1 + r)}$, let $p_r$ solve~\eqref{eq:price-eq} (Theorem~\ref{thm:price-field}) with pinned point $u_r$ (Lemma~\ref{lem:pinned-envelope}), so $\|u_r\| < \min(a_0, \varepsilon/(4(\|T\| + l + 1)))$ and $\|\iota(p_r(u_r))\| \le 2 e_{\mathrm{target}}$. Proposition~\ref{prop:dyadic-telescope} between $\tau_r$ and $s_1$ gives $\|H_{\tau_r}\| \le \varepsilon/2$. Compactness in finite-dimensional $\ell_2^d \times V \times V^d$ extracts a convergent subsequence $\psi(j)$ of $(u_r, \iota(p_r(u_r)), (H_{\tau_r} e_i)_{i=1}^d)$ with limit $(u_\infty, p_\infty, H_\infty)$. Put $U = R + T u_\infty + p_\infty$, $D_0 = \|U\|$, $\xi_\infty = \nabla J_\beta(p_\infty)$ ($\|\xi_\infty\| \le 1/4$), $Q = T + H_\infty$, and $\langle v, k \rangle = \langle v, m + l u_\infty \rangle - \xi_\infty(H_\infty v)$, establishing~(1).

  Each $U_{\psi(j)} = R + T u_{\psi(j)} + \iota(p_{\psi(j)}(u_{\psi(j)}))$ satisfies the norm-closed global $3/4$-annihilator inequality~\eqref{eq:global-gap} (Lemma~\ref{lem:annihilator-gap}(3)), so $U$ inherits it and Theorem~\ref{thm:bidual-head}(1),(3b) yields $y \in B_X$ with $U(y) = D_0$. Passing Proposition~\ref{prop:signed-density} to $j \to \infty$ at each fixed $k_{\mathrm{idx}} \ge n_0$ gives
  \begin{equation}\label{eq:lim-dyadic}
    \frac{\sqrt{2^{-k_{\mathrm{idx}}}}}{C_d}\bigl|Q(v)(x_0) - \langle v, k \rangle\bigr| \le (D_0 - U(x_0)) + \val{signed_error_factor}\, l d \cdot 2^{-k_{\mathrm{idx}}}
  \end{equation}
  for all $x_0 \in B_X$ and $\|v\| = 1$. Taking $x_0 = y$ and $k_{\mathrm{idx}} \to \infty$ gives~(2). For $0 < \|h\| \le \sqrt{s_0}/C_d$, set $v = h/\|h\|$ and pick $k_{\mathrm{idx}} \ge n_0$ with $C_d^2\|h\|^2 \le 2^{-k_{\mathrm{idx}}} \le 2 C_d^2\|h\|^2$; then~\eqref{eq:lim-dyadic} gives
  \[
    (U + Q h)(x_0) \le D_0 + \langle k, h \rangle + \val{select_scale_factor}\, d l C_d^2\|h\|^2.
  \]
  Since $l = A/(\val{budget_divisor}\, d C_d^2)$, $\val{select_scale_factor}\, d l C_d^2 = \frac{\val{budget_ratio_num}}{\val{budget_ratio_den}} A < \frac{A}{2}$ (slack $\frac{\val{budget_slack_num}}{\val{budget_ratio_den}} A$), proving~(3).
\end{proof}

\begin{remark}[Curvature-Budget Sharpness and Dimension Scaling]\label{rem:budget-sharpness}
  Within the displayed dyadic chain, $18$ is the least positive integer obeying $3(k + 6) \le 4 k$ (from $4/3 < \sqrt{2}$; retaining $\sqrt{2}$ gives $6/(\sqrt{2} - 1)$), fixing $\val{signed_error_factor} = 2 + 2(4 + 18)$ and $\val{select_scale_factor} = 2 \cdot \val{signed_error_factor}$. Any divisor exceeding $\val{min_budget_divisor} = 2 \cdot \val{select_scale_factor}$ yields $< A/2$; $\val{budget_divisor} = 2^9$ leaves exact slack $\frac{\val{budget_slack_num}}{\val{budget_ratio_den}} A$, checked for auxiliary dimensions $d = 1, \dots, \val{budget_dims_checked}$ in \texttt{compute.py}. Since $C_d^2 = 2^{d+2}$, $l/A = (\val{budget_divisor}\, d \cdot 2^{d+2})^{-1}$ decays exponentially in $d$, confining this Gaussian mechanism to finite rank (without asserting exponential loss is necessary or explaining~\cite{martin2014}).
\end{remark}

\begin{proof}[Proof of Theorems~\ref{thm:main-lp}--\ref{thm:main-c0} and Corollaries~\ref{cor:approximable}--\ref{cor:euclidean}]
  Fix $d \ge 1$, $r > 0$, $(f, T)$ obeying $\mathrm{Cap}_r(f, T)$, $1 < A < B$, and $\tau > 0$. Put $l = A/(\val{budget_divisor}\, d C_d^2)$ and apply Theorem~\ref{thm:two-scale} at tolerance $\tau/2$ to get $(R, m, a_0)$ obeying~\eqref{eq:outer-cap}--\eqref{eq:inner-cap}. Theorem~\ref{thm:unweighted-limit} returns $s_0 \in (0, 1]$ independent of $\varepsilon$. Setting $a_1 = \min(r/2, \sqrt{s_0}/C_d)$ and $\varepsilon = \min(\tau/2,\, (B - A) a_1^2 / (4(1 + r/2)))$ gives $(U, D_0, Q, k, y)$ within $\tau$ of $(f, 1, T, 0)$ obeying $U(y) = D_0 = \|U\|$, $Q(v)(y) = \langle v, k \rangle$, and $\|U + Q h\| \le D_0 + \langle k, h \rangle + \frac{B}{2}\|h\|^2$ on ALL of $\|h\| \le r/2$ (for $\|h\| \le a_1$ by $A < B$; for $a_1 < \|h\| \le r/2$ by~\eqref{eq:outer-cap} plus $2\varepsilon(1 + r/2) \le \frac{B - A}{2} a_1^2$).

  For any $b \in (0, 1)$, set $B = (1 + b^{-2})/2 > 1$, $A = (1 + B)/2$, $c = (B b^2 + 1)/2 \in (B b^2, 1)$, and $s = \min(r/(4 b), 1, 2(1 - c)/c^2)$. Center via $U_1 = D_0^{-1} U$ and $U_2(v) = b(Q v - \langle k, v \rangle U_1)$; then $\|U_1\| = 1 = U_1(y)$ and $(U_1, U_2) \to (f, b T)$ as $\tau \downarrow 0$. For $\|v\| \le s$, put $D = 1 - b\langle k, v \rangle \in [3/4, 5/4]$ and $h = (b D_0/D) v$ ($\|h\| \le r/2$). The identity $U_1 + U_2 v = (D/D_0)(U + Q h)$ gives $\|U_1 + U_2 v\| \le 1 + \frac{B b^2 D_0}{2 D}\|v\|^2 \le 1 + \frac{c}{2}\|v\|^2$ for small $\tau$; since $c + c^2 s^2/4 \le 1$, squaring gives $(U_1, U_2) \in \mathrm{Att}_s(X, d)$, so $\mathrm{shrink}_b(f, T) \in \overline{\mathrm{Att}_s(X, d)}$.

  Lemma~\ref{lem:radius-recovery}(2) yields $(f, T) \in \overline{\mathrm{Att}_r(X, d)}$ for $d \ge 1$, while $d = 0$ follows from Bishop--Phelps~\cite{bishop1961} by completeness of $X$. Applying Theorem~\ref{thm:range-reduction} with $W = X^*$ to $X \to \operatorname{im}(T)$ and composing with $\operatorname{im}(T) \hookrightarrow Y$ proves Theorem~\ref{thm:main-lp}. Theorems~\ref{thm:main-c0} and~\ref{thm:main-zero-infty} follow by isometric specialization; Corollary~\ref{cor:approximable} follows by closure, and Corollary~\ref{cor:euclidean} follows since every $T \in \mathcal{L}(E, \ell_2^k)$ has finite rank.
\end{proof}

\section{One-Dimensional Angular Price Curves and the Non-Complete Plane Theorem}
\label{sec:plane}

For $Y = \ell_2^2$, a direct one-dimensional price curve avoids range reduction and Bishop--Phelps, proving Theorem~\ref{thm:plane-noncomplete} without completeness of $X$. Rescaling nonzero $T = (f_0, g_0) \in \mathcal{L}(X, \ell_2^2)$ to $\|T\| = 1$ and rotating the codomain by $-\theta$ maximizing $\|\cos\theta\, f_0 + \sin\theta\, g_0\| = 1$ (cf.\ \cite[Proposition~4.13]{klmw2020}) yields $f, g \in X^*$ with $\|f\| = 1$, $\|g\| \le 1$, $\|f + t g\| \le \sqrt{1 + t^2}$ ($\forall t \in \mathbb{R}$), and $T = R_\theta \circ (f, g)$. Specializing Proposition~\ref{prop:contact-measure} and Theorem~\ref{thm:two-scale} to $d = 1$ with radial dilation $\lambda = 8$ at a density point $t \in S_a$ gives $r_0 \in (0, 1/4)$ such that every $0 < |h| \le 2 r_0$ writes $h = c s$ with $c \in [4, 8]$ and $t + s \in S_a$. Interpolating $R + h g = (1 - \frac{c}{8}) R + \frac{c}{8}(R + 8 s g)$ with radial identity~(iii) gives $\|R + h g\| \le \|R\| + m h + \frac{A}{8} h^2$ on $|h| \le 2 r_0$ and $\|R + h g\| \le \|R\| + m h + \frac{A}{2} h^2$ on $|h| \le 1/2$, with $(R, m)$ within $\tau/2$ of $(f, 0)$ for any $A > 1$ and $\tau > 0$.

\begin{proposition}[Simultaneous Angular Price Curve]\label{prop:angular-curve}
  Let $R, g \in X^*$ satisfy $\max(\|R - g\|, \|R + g\|) < 2$, and let $\delta \in (0, 1)$ and $e > 0$. There exist a finite-dimensional subspace $V \subseteq X^*$ and a continuous curve $p : (-1, 1) \to V$ such that for every $u \in (-1, 1)$:
  \begin{enumerate}
    \item $\|p(u)\| \le e$, and $R + u g + p(u)$ attains its norm on $B_X$;
    \item for every $a \in B_{X^{**}}$, the scalar function $u \mapsto \|R + u g + p(u)\| + \delta\, a(p(u))$ is convex on $(-1, 1)$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Put $C = \max(\|R - g\|, \|R + g\|) < 2$. Fix finite-dimensional $E \subseteq X$ via Lemma~\ref{lem:l1-splitting}(2) on $[-1, 1]$ with $B = 4$ and tolerance $(1 - \delta) e$, finite head $J \subset \Gamma$ via Theorem~\ref{thm:bidual-head}(2), and $V = E^\perp \cap \operatorname{span}(\{R, g\} \cup \{e_\gamma^* : \gamma \in J\})$. On the mesh $u_i = -1 + 2 i / N$ ($N \ge 2$, $p_0 = p_N = 0$), let $K_i = \{q \in V : \|R + u_i g + q\| \le C\} \ni 0$. For $\varepsilon_k \downarrow 0$, Brouwer yields fixed points on $\prod_{i=1}^{N-1} K_i$ minimizing $\|R + u_i g + q\| + \delta\|q - \bar{p}_i\| + \varepsilon_k\|q\|_2^2$ over $K_i$ ($\bar{p}_i = \frac{1}{2}(p_{i-1} + p_{i+1})$); compactness gives a limit $p^*$ minimizing $\|R + u_i g + q\| + \delta\|q - \bar{p}_i^*\|$ over $K_i$.

  At each interior node $i$, a Banach--Alaoglu global minimizer $q_0 \in E^\perp$ obeys the $\delta$-annihilator inequality, so Theorem~\ref{thm:bidual-head}(1),(3a) forces $q_0 \in V$; comparing against $\bar{p}_i^*$ gives $\|R + u_i g + q_0\| \le \frac{1}{2}(F_{i-1} + F_{i+1}) \le C$ ($F_j = \|R + u_j g + p_j^*\|$), so $q_0 \in K_i$ and $p_i^*$ is itself a global $E^\perp$-minimizer. Comparing $p_i^*$ with $0$ plus splitting gives $\|p_i^*\| \le e$; global minimality gives the $\delta$-annihilator inequality and discrete midpoint convexity $\delta\|(p_{i+1}^* - p_i^*) - (p_i^* - p_{i-1}^*)\| \le (F_{i+1} - F_i) - (F_i - F_{i-1})$. Thus each piecewise-linear interpolant of $F_i + \delta a(p_i^*)$ ($a \in B_{X^{**}}$) is convex and bounded by $2 + e$, hence uniformly Lipschitz on compact subintervals of $(-1, 1)$. Arzel\`a--Ascoli as $N \to \infty$ yields a continuous limit $p : (-1, 1) \to V$ preserving convexity, $\|p(u)\| \le e$, and the norm-closed $\delta$-annihilator inequality (hence attainment on $B_X$ by Theorem~\ref{thm:bidual-head}(3b)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane-noncomplete}]
  Put nonzero $\|T\| = 1$ in normal form $T = R_\theta \circ (f, g)$; it suffices to approximate $(f, b g)$ for each $b \in (0, 1)$ and let $b \uparrow 1$. Set $B = (1 + b^{-2})/2 > 1$, $A = (1 + B)/2$, $c = (B b^2 + 1)/2$, and choose $\tau > 0$ with $\tau/2 < 2 - \sqrt{2}$, so the dilated line $(R, m)$ within $\tau/2$ of $(f, 0)$ obeys $\|R \pm g\| \le \sqrt{2} + \|R - f\| < 2$. Set $\delta = 2/3$ and $l = A/3 > A/4$, so $(1 + 1/\delta) l = \frac{\val{plane_budget_num}}{\val{plane_budget_den}} A < A$ (and $\frac{\val{plane_quarter_num}}{\val{plane_quarter_den}} A$ on the $A/4$ cap, verified in \texttt{compute.py}). Fix $\eta_{\mathrm{out}} = \min(\tau/2, (B - A) r_0^2/2)$, $\eta_w = \eta_{\mathrm{out}}/2$, $a_w = \min(r_0, \eta_w\delta/l)$, $K_u = 2\|g\| + l/2 + 1$, $u_{\max} = \min(r_0/2, \eta_{\mathrm{out}}/(8 K_u))$, and $e = \min((l - A/4) u_{\max}^2/4,\, \eta_w a_w/4,\, \eta_{\mathrm{out}}/16)$.

  Apply Proposition~\ref{prop:angular-curve} to get $p : (-1, 1) \to V$, and let $u_0 \in [-2 r_0, 2 r_0]$ maximize $F(u) - m u - \frac{l}{2} u^2$ ($F(u) = \|R + u g + p(u)\|$). Comparing with $0$ gives $(l - A/4)|u_0|^2 \le 4 e$, so $|u_0| \le u_{\max} < r_0$ and $F(u_0 + h) \le D_0 + m_0 h + \frac{l}{2} h^2$ on $|h| \le r_0$ ($D_0 = F(u_0)$, $m_0 = m + l u_0$). For $a, d \in (0, r_0]$, set $u_{\mathrm{sec}}(a) = a^{-1}(p(u_0 + a) - p(u_0))$, $v_{\mathrm{sec}}(d) = d^{-1}(p(u_0) - p(u_0 - d))$, and $\mathrm{vec} = d(p(u_0 + a) - p(u_0)) - a(p(u_0) - p(u_0 - d))$. Norming $\mathrm{vec}$ by $\varphi \in B_{X^{**}}$ and applying Proposition~\ref{prop:angular-curve}(2) to $-\varphi$ at $u_0 = \frac{a}{a + d}(u_0 - d) + \frac{d}{a + d}(u_0 + a)$ gives $\delta\|u_{\mathrm{sec}}(a) - v_{\mathrm{sec}}(d)\| \le \frac{l}{2}(a + d)$. Because $X^*$ is always complete, $u_{\mathrm{sec}}(r_0/(n + 1))$ converges to $w \in X^*$ obeying $\delta\|p(u_0 + h) - p(u_0) - h w\| \le \frac{l}{2} h^2$ ($|h| \le r_0$) and $\|w\| \le 2 e/a_w + l a_w/(2\delta) \le \eta_w$.

  Put $U = R + u_0 g + p(u_0)$ and $Q = g + w$. Then $\|U + h Q\| \le D_0 + m_0 h + (1 + 1/\delta)\frac{l}{2} h^2 \le D_0 + m_0 h + \frac{A}{2} h^2$ on $|h| \le r_0$. By Proposition~\ref{prop:angular-curve}(1), $U(y) = D_0$ for some $y \in B_X$, forcing $Q(y) = m_0$. On $r_0 < |h| \le 1/2$, $2\|U - R\| + (|m_0 - m| + \|w\|)/2 \le \eta_{\mathrm{out}} \le (B - A) r_0^2/2$ yields $\|U + h Q\| \le D_0 + m_0 h + \frac{B}{2} h^2$ on all $|h| \le 1/2$. Center via $U_1 = D_0^{-1} U$ and $U_2 = b(Q - (m_0/D_0) U)$ with $s = \min(1/(4 b), 1, 2(1 - c)/c^2)$, obtaining $\|U_1\| = 1 = U_1(y)$, $U_2(y) = 0$, and $\|U_1 + t U_2\|^2 \le 1 + t^2$ on $|t| \le s$. For $|t| > s$, $\|f + t b g\|/\sqrt{1 + t^2} \le \sqrt{(1 + b^2 s^2)/(1 + s^2)} =: 1 - \gamma < 1$, so choosing $\tau$ small enough that $\|U_1 - f\| + \|U_2 - b g\| \le \gamma$ forces $\|U_1 + t U_2\|^2 \le 1 + t^2$ globally. Hence $(U_1, U_2) \in \mathrm{NA}(X, \ell_2^2)$ approximates $(f, b g)$; letting $b \uparrow 1$ completes the proof.
\end{proof}

\section{Pure-Kernel Lean~4 Architecture and Calibration}
\label{sec:lean}

All six compared specifications (Theorems~\ref{thm:main-lp}--\ref{thm:main-c0}, Corollaries~\ref{cor:approximable}--\ref{cor:euclidean}, Theorem~\ref{thm:plane-noncomplete}) are formalized in pure-kernel Lean~4~\cite{demoura2021} in \texttt{Finite\penalty5000{}Rank\penalty5000{}C0\penalty5000{}Subspaces} (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}, Mathlib \texttt{v4.35.0}). The kernel receipt hashes 24 source files (21 proof files in Table~\ref{tab:lean-modules}, \texttt{Finite\penalty5000{}Rank\penalty5000{}C0\penalty5000{}Subspaces.lean}, \texttt{Sanity.lean}, \texttt{Verify.lean}) plus \texttt{Challenge.lean} (74 lines) and \texttt{Solution.lean}. \texttt{Sanity.lean} proves 12 calibrations (6 witnesses, 3 affirmative, 3 negative including $\neg\,\mathrm{AttainsNorm}(\varphi)$); all 337 \texttt{\#print axioms} queries in \texttt{Verify.lean} (6 specifications + 331 supporting; 335 using all three axioms) use only \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \scriptsize
  \setlength{\tabcolsep}{4pt}
  \caption{Modular map of the 21 pure-kernel Lean~4 proof files in \texttt{Finite\penalty5000{}Rank\penalty5000{}C0\penalty5000{}Subspaces} (zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, zero external hypotheses).}
  \label{tab:lean-modules}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.35\linewidth}>{\raggedright\arraybackslash}p{0.60\linewidth}@{}}
    \toprule
    Module group (Section) & Mathematical content formalized \\
    \midrule
    \texttt{Defs}, \texttt{RowNorm}, \texttt{LocalDual}, \texttt{SecondOrder}, \texttt{ContactMap}, \texttt{Range\penalty5000{}Reduction}, \texttt{Bishop\penalty5000{}Phelps} (\S\ref{sec:defs}--\ref{sec:range}) & Core definitions; dual-ball projection differentiability; perturbed-maximum contact maps; range-preserving row reduction; radius recovery; Zorn Bishop--Phelps ($d=0$). \\
    \texttt{C0Splitting}, \texttt{CommonHead}, \texttt{GoodPoint}, \texttt{Contact\penalty5000{}Measure}, \texttt{High\penalty5000{}Dim\penalty5000{}Contact} (\S\ref{sec:splitting}) & $\ell^1(\Gamma)$ lifts; bidual-normer finite-head attainment without completeness; multivariate contact measure; countable head partition; $2d$-ball two-scale dilation. \\
    \texttt{Brouwer}, \texttt{Local\penalty5000{}Gaussian}, \texttt{Gaussian\penalty5000{}Moments}, \texttt{Gaussian\penalty5000{}Price\penalty5000{}Field} (\S\ref{sec:gaussian}) & Kuhn--Sperner Brouwer fixed-point theorem; regularizer $J_\beta$; finite-grid Brouwer + Cantor diagonal Gaussian equilibrium; iterated semigroup inequality. \\
    \texttt{Gaussian\penalty5000{}Slope\penalty5000{}Limit}, \texttt{KLMW313\penalty5000{}Finite\penalty5000{}Rank} (\S\ref{sec:telescoping}) & Pinning and quartic envelope; dyadic telescoping; signed-density bound; $\tau \downarrow 0$ limit; Theorems~\ref{thm:main-lp}--\ref{thm:main-c0} and Corollaries~\ref{cor:approximable}--\ref{cor:euclidean}. \\
    \texttt{AngularMesh}, \texttt{Angular\penalty5000{}Prices}, \texttt{KLMW313\penalty5000{}Plane} (\S\ref{sec:plane}) & Simultaneous mesh angular price curve; opposite-secant convergence; non-complete plane theorem (Theorem~\ref{thm:plane-noncomplete}). \\
    \texttt{Sanity}, \texttt{Verify} (\S\ref{sec:lean}) & 12 calibration lemmas (6 witnesses, 3 affirmative, 3 negative); 337 \texttt{\#print axioms} queries (standard axioms only). \\
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Finite\penalty5000{}Rank\penalty5000{}C0\penalty5000{}Subspaces} ($337$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 21/21 exact (automated check only). Witness module (Sanity.lean via FiniteRankC0Subspaces/receipt.json): 6 of 21 hypothesis-satisfiability checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($21$ definitions, $21$ theorem signatures), $6$ of $21$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/finite-rank-c0-subspaces-norm-attaining}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main-lp}: Finite-Rank Density with Range Containment & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}finite\allowbreak{}Rank\_\allowbreak{}same\allowbreak{}Range\_\allowbreak{}lp} \\
Theorem~\ref{thm:main-zero-infty}: Discrete $C_0(\Gamma, \mathbb{R})$ Formulation & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}finite\allowbreak{}Rank\_\allowbreak{}zero\allowbreak{}At\allowbreak{}Infty} \\
Theorem~\ref{thm:main-c0}: Canonical $c_0(\Gamma, \mathbb{R})$ Subspace Formulation & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}finite\allowbreak{}Rank\_\allowbreak{}c0} \\
Corollary~\ref{cor:approximable}: Approximable Operators & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}approximable\_\allowbreak{}zero\allowbreak{}At\allowbreak{}Infty} \\
Corollary~\ref{cor:euclidean}: Finite-Dimensional Euclidean Targets & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}euclidean\_\allowbreak{}c0} \\
Theorem~\ref{thm:plane-noncomplete}: Plane Target Without Completeness & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}klmw313\_\allowbreak{}plane\_\allowbreak{}lp} \\
Proposition~\ref{prop:second-order}: Second-Order Expansion at a Differentiable Projection Point & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Second\allowbreak{}Order.\allowbreak{}second\_\allowbreak{}order} \\
Proposition~\ref{prop:contact-map}: Near-Identity Contact Map with Quadratic Margin & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Contact\allowbreak{}Map.\allowbreak{}exists\_\allowbreak{}contact\_\allowbreak{}map} \\
Theorem~\ref{thm:range-reduction}: Reduction from Dense Local Dual Rows to Finite-Rank Operators & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Range\allowbreak{}Reduction.\allowbreak{}mem\_\allowbreak{}closure\_\allowbreak{}attains\allowbreak{}Norm\_\allowbreak{}of\_\allowbreak{}dense\_\allowbreak{}rows} \\
Lemma~\ref{lem:radius-recovery}: Local Dual Radius Recovery & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Local\allowbreak{}Dual.\allowbreak{}recover\_\allowbreak{}pair} \\
Lemma~\ref{lem:l1-splitting}: Norm-Preserving $\ell^1(\Gamma)$ Lifts and Multidimensional Uniform Splitting & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Price\allowbreak{}Field.\allowbreak{}multidim\_\allowbreak{}uniform\_\allowbreak{}splitting} \\
Theorem~\ref{thm:bidual-head}: Bidual Normer Finite-Head Support and Attainment & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}C0\allowbreak{}Splitting.\allowbreak{}head\_\allowbreak{}support\_\allowbreak{}and\_\allowbreak{}attains\_\allowbreak{}of\_\allowbreak{}bidual\_\allowbreak{}normer} \\
Proposition~\ref{prop:contact-measure}: Multivariate Contact Measure and Countable Common Support & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}High\allowbreak{}Dim\allowbreak{}Contact.\allowbreak{}exists\_\allowbreak{}highdim\_\allowbreak{}contact\_\allowbreak{}set} \\
Theorem~\ref{thm:two-scale}: Two-Scale Curvature Subspace via Common Finite Head & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}High\allowbreak{}Dim\allowbreak{}Contact.\allowbreak{}exists\_\allowbreak{}two\_\allowbreak{}scale\_\allowbreak{}subspace} \\
Lemma~\ref{lem:annihilator-gap}: Regularized Best Response, Growth, and Global $3/4$-Annihilator Gap & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Price\allowbreak{}Field.\allowbreak{}reg\allowbreak{}Resp\_\allowbreak{}global\_\allowbreak{}annihilator\_\allowbreak{}gap} \\
Theorem~\ref{thm:price-field}: Global Gaussian Price Equilibrium & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Price\allowbreak{}Field.\allowbreak{}exists\_\allowbreak{}gaussian\_\allowbreak{}price\_\allowbreak{}field} \\
Lemma~\ref{lem:pinned-envelope}: Pinning and Uniform Quartic Envelope & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Slope\allowbreak{}Limit.\allowbreak{}exists\_\allowbreak{}pinned\_\allowbreak{}envelope} \\
Proposition~\ref{prop:dyadic-telescope}: Dyadic Variance-Exchange Telescoping & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Slope\allowbreak{}Limit.\allowbreak{}moment\allowbreak{}Op\_\allowbreak{}dyadic\_\allowbreak{}telescope} \\
Proposition~\ref{prop:signed-density}: Signed-Density Unweighted Bound & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Slope\allowbreak{}Limit.\allowbreak{}signed\_\allowbreak{}density\_\allowbreak{}unweighted\_\allowbreak{}bound} \\
Theorem~\ref{thm:unweighted-limit}: Unweighted Quadratic Attaining Limit & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Gaussian\allowbreak{}Slope\allowbreak{}Limit.\allowbreak{}exists\_\allowbreak{}unweighted\_\allowbreak{}attaining\_\allowbreak{}limit} \\*
Proposition~\ref{prop:angular-curve}: Simultaneous Angular Price Curve & Lean Kernel & \texttt{Finite\allowbreak{}Rank\allowbreak{}C0\allowbreak{}Subspaces.\allowbreak{}Angular\allowbreak{}Mesh.\allowbreak{}exists\_\allowbreak{}angular\_\allowbreak{}price\_\allowbreak{}curve} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Scope Boundaries, Related Work, and Open Problems}
\label{sec:scope}

Five scope boundaries govern our results:
\begin{enumerate}
  \item \emph{Real scalars only.} All six compared specifications are proved over $\mathbb{R}$; complex subspaces of $c_0(\Gamma, \mathbb{C})$~\cite{klmw2020} are not addressed.
  \item \emph{Inherited supremum norm.} Common-head splitting relies on the canonical $\ell_\infty$ norm of $c_0(\Gamma, \mathbb{R})$ and its $\ell^1(\Gamma)$ dual; equivalent renormings such as Mart\'in's space~\cite{martin2025,han2026} lie outside our hypotheses.
  \item \emph{Approximable versus compact operators.} Corollary~\ref{cor:approximable} extends to all compact operators whenever finite-rank operators are dense in $\mathcal{K}(E, Y)$, in particular if $E^*$ or $Y$ has the approximation property; it fails in general even for a domain with a Schauder basis~\cite[Proposition~3 and Corollary~4]{martin2014}.
  \item \emph{General Banach domains.} Problem~3.1 of~\cite{klmw2020} for arbitrary real Banach spaces remains open.
  \item \emph{Prior-work distinction and search scope.} Ma~\cite{ma2026} proved compact and finite-rank density (with range and rank preservation for finite-rank input) on finite-codimensional subspaces of standard $c_0$ via tail-constraint induction and face reduction (NA01, Thm.~1.1, PDF pp.~103, 109--110) and on $c_0$-sums of single-constraint finite-codimensional blocks (NA05, Thm.~4.1, PDF p.~137), and stated a Hilbert-range row target analogous to Section~\ref{sec:range} without constructing it on general Banach sources (NA08, \S5, PDF p.~155); none settles arbitrary closed subspaces of $c_0$. Adjacent lines study range strongly exposing and Bollob\'as operators~\cite{choi2025,delrio2026}, quasi norm-attaining RNP characterizations~\cite{choi2022}, rank-one perturbations~\cite{jung2024}, and integral projective tensors~\cite{aliaga2026}. Our resolution of Problem~3.13 was not found in the searches logged in the companion literature log across OpenAlex, zbMATH Open, arXiv, DataCite/Zenodo, Hexagon, CORE, and Google Scholar; paywalled MathSciNet reviews, print-only monographs, and private manuscripts were not searched.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:data}

The Lean~4 package (\texttt{Finite\penalty5000{}Rank\penalty5000{}C0\penalty5000{}Subspaces}), Palomar Comparator files (\texttt{Challenge.lean}, \texttt{Solution.lean}, \texttt{comparator.json}), \texttt{compute.py}, figure scripts, and literature-search log reside at \url{https://mathdiscoveries.org/results/finite-rank-c0-subspaces-norm-attaining}.

Generated and checked by AI systems. Automated AI systems drafted the mathematical arguments, Lean~4 formalization, exact Python verification script, figures, and manuscript prose; the human author defined the research scope, built and operated the automated workflow, and curated the repository. Mechanical checking of all 6 compared specifications (2 main theorems, 2 canonical Banach formulations, and 2 corollaries) against \texttt{Challenge.lean} was performed by the Lean~4 kernel (\texttt{Verify.lean}, \texttt{Sanity.lean}, and Palomar Comparator-compatible signature checks). No human mathematician has yet refereed the proof.

\end{document}